\documentclass[11pt]{article}
\usepackage[margin=.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,hyperref,booktabs,array}
\definecolor{ink}{HTML}{174B60}
\hypersetup{colorlinks=true,linkcolor=ink,urlcolor=ink,pdfauthor={Jonathan Alter}}
\newtheorem{thm}{Theorem}\newtheorem{cor}[thm]{Corollary}
\newcommand{\br}{\operatorname{brk}}\newcommand{\rk}{\operatorname{rk}}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}
\newcommand{\norm}[1]{\lVert #1\rVert}
\begin{document}
\begin{center}
{\Large\bfseries Scalar nonadditivity of real and complex border rank\\[4pt]
\large Exact cancellation, quantitative stabilization and local branching}\\[10pt]
Jonathan Alter
\end{center}
\begin{abstract}
We give a rational counterexample to scalar border-rank additivity over both the real and complex fields: a tensor of format $13\times11\times13$ has border rank fourteen, while adjoining $s\ge1$ disjoint nonzero scalars gives border rank $13+s$. This answers the rank-one border-rank additivity question posed by Landsberg in Problem 2 of Buczy\'nski--Postinghel--Rupniewski and identifies a failure below the full-square example of side fourteen. The proof uses a certified finite product intersection, a quadratic residue relation, and a missing-point obstruction valid at arbitrary degeneration scales. Conversely, scalar cancellation holds in every format through budget six, and at budget seven for old tensors with a regular six-square matrix pair. For budget-six approximation, a positive Tucker-deficiency distance gap yields an effective polynomial threshold independent of ambient dimensions, the number of added axes and their weight ratios. We also prove exact stabilization for nearest fits with a full mode and a finite rank-one intersection (without multiplicity or spanning restrictions), for certain positive-dimensional intersections, and for all-deficient $(5,5,5)$ nearest fits having ordinary six-term decompositions in Kruskal general position. We retain the quantitative extraction theorem under a contraction margin, unconditional at rank two, and the separated near-optimal families and local branching results. The first universal cancellation failure in either field is between budgets seven and thirteen; its exact value remains open.
\end{abstract}
\noindent\textbf{AI disclosure.} Jonathan Alter set the research objectives. AI systems generated the mathematical results, proofs, and manuscript. No independent human mathematical or formal verification is claimed.

\section{Statements and notation}
All tensors are three-way unless specified otherwise. Use Euclidean border rank over $F=\R,\C$, ordinary rank denoted by $\rk$, Frobenius norm and orthogonal direct sums. Let $D_w=\sum_{l=1}^s w_l e_l^{\otimes3}$ on disjoint new axes, with $w_l\ne0$, and $j_w(X)=X\oplus D_w$. Write $D_s=D_{\mathbf 1}$ and $j_M=j_{(M,\ldots,M)}$. For old target $T$ and budget $k$ define
\[
 d=\min_{\br X\le k}\norm{T-X},\qquad
 S_M=j_M(T),\qquad r=k+s .
\]
The minimum exists by coercivity and closedness, and equals the ordinary infimum. A metric stabilization assertion means that the augmented distance at budget $k+s$ is $d$ and the full border and ordinary optimizer sets are exactly the respective embedded sets under $j_w$, including empty ordinary optimizer sets. The old mode ranks are the ranks of its three flattenings. The Tucker-feasible set $\mathcal T_k$ consists of tensors with every mode rank at most $k$; it need not be the border-rank set.

The first failure of \emph{unrestricted scalar cancellation} means the smallest budget $k$ for which there exist $B,s,w$ with $\br B>k$ and $\br(B\oplus D_w)\le k+s$. This is not the same as failure of metric stabilization, or failure under a full-budget-mode best-fit hypothesis. The following results will be proved, using the precise supplementary proofs included in the source package where indicated.

\begin{center}
\begin{tabular}{@{}p{.36\linewidth}p{.55\linewidth}@{}}
\toprule
Question & Result over both $F=\R,\C$\\
\midrule
Universal scalar cancellation & Holds through budget 6; ordinary diagonal addition is not being asserted as a new rank theorem.\\
First universal cancellation failure & Between budgets 7 and 13; explicit rational example at 13.\\
Next regular sector & Cancellation at budget 7 when two old mode ranks are 6 and a contraction between them is invertible.\\
Metric at budget 6 & Exact stabilization for the two-full-nearest-fit class, and additional one-full and all-deficient classes below.\\
Uniform quantitative threshold & Polynomial in the positive normalized Tucker-bad gap, independent of ambient dimensions, $s$ and weight ratios.\\
\bottomrule
\end{tabular}
\end{center}
\noindent The hypotheses in the last three rows matter: this is not a proof of unconditional budget-seven cancellation, nor of universal positive-loss metric stabilization at budget six for arbitrary deficient nearest fits.

\begin{thm}\label{main}
For $k=2$ and rational $T$ of rank greater than one, an integer $M_0$ and rational $\eta>0$ of polynomial bit length can be computed in polynomial time in the dense input and $\log(s+1)$. For every $M\ge M_0$, in both fields the complete border and ordinary optimizer sets at budget $r$ are the images under $j_M$ of the respective original sets. The distance is $d$.

For $\br Y\le r$, $\norm{S_M-Y}^2\le d^2+\eta$, let $C$ be the old block and $h$ the norm of the remaining error. There is a continuous extraction $X$ of border rank at most $k$, of ordinary rank at most $k$ for ordinary feasible $Y$, satisfying
\[
 \norm{C-X}\le K h^3/M^2,\qquad
 \norm{S_M-Y}^2\ge\norm{T-X}^2+h^2/2.
\]
Each squared-loss sublevel up to $d^2+\eta$ strongly deformation retracts onto its embedded original sublevel, for both conventions.
\end{thm}

\paragraph{Proof files.}
The main paper develops the new obstruction, the exact cancellation and metric arguments, and the quantitative extraction. The proofs of auxiliary structural lemmas cited by part and section are supplied in the same distribution. The source archive includes four numbered proof supplements: \emph{Part I: Preliminary Reductions} (the full small-budget reductions and computations), \emph{Part II: Supplementary Proofs} (the budget-six branch assembly and full-mode metric certificates, sections S01--S52), \emph{Part III: Paired Metric and Budget-Seven Reductions} (the two-full paired metric argument and compact threshold proof), and \emph{Part IV: Further Scalar Proofs} (the budget-seven local six-square constituents, finite incidence and uniform threshold details, and the budget-thirteen certificate). They are part of the proof, not external unpublished assumptions. The precise supporting paths and executable certificates are listed in the ancillary README. The main text does not reproduce every local Jordan-form case or finite certificate.

\section{A rational obstruction at budget thirteen}\label{obstruction13}
\begin{thm}
There is a rational tensor $B$ of format $13\times11\times13$ such that
\[
 \boxed{\br_{\R}B=\br_{\C}B=14,\qquad
 \br_F(B\oplus D_w)=13+s\quad(w_l\ne0).}
\]
It can be chosen so that every best border-rank-thirteen fit has mode ranks $(13,11,13)$ in its original ambient spaces. Strict decrease of the optimal distance holds throughout a common open neighborhood of this tensor, uniformly in the nonzero weights and the number of scalars.
\end{thm}

\subsection{An exact finite pair configuration}
Use descending coefficient coordinates $a\in\mathbb P^2$, $b\in\mathbb P^4$. For $j=0,\ldots,5$ put $v_j=(j^2,j,1)^t$, $w_j=(j^4,j^3,j^2,j,1)^t$. The six bilinear equations $(v_j^ta)(w_j^tb)=0$ have exactly the fifteen complementary two-root and four-root monic factor pairs of $\prod_{j=0}^{5}(t-j)$. They are simple: the affine derivative on lower coefficients consists, up to row permutation and nonzero row multipliers, of the two- and four-root evaluation Vandermonde matrices. Fix the reference
\[
 a_*=(1,-1,0)^t,\qquad b_*=(1,-14,71,-154,120)^t .
\]
For complete reproducibility, the following rows give the fifteen row-major entries of each $5$-by-$3$ integer matrix $G_j$:
{\small\setlength{\arraycolsep}{2.2pt}
\[
\begin{array}{c|rrrrrrrrrrrrrrr}
0 & -10258 & 97 & 53 & 5 & 33 & 65 & 62 & 51 & 100 & 38 & 61 & 45 & 74 & 27 & 64\\
1 & 22574 & 36 & 17 & 96 & 12 & 79 & 32 & 68 & 90 & 77 & 18 & 39 & 12 & 93 & 9\\
2 & 7673 & 42 & 60 & 71 & 12 & 45 & 55 & 40 & 78 & 81 & 26 & 70 & 61 & 56 & 66\\
3 & 1606 & 7 & 70 & 1 & 11 & 92 & 51 & 90 & 100 & 85 & 80 & 0 & 78 & 63 & 42\\
4 & -9857 & 93 & 41 & 90 & 8 & 24 & 72 & 28 & 30 & 18 & 69 & 57 & 11 & 10 & 40\\
5 & -10709 & 62 & 13 & 38 & 70 & 37 & 90 & 15 & 70 & 42 & 69 & 26 & 77 & 70 & 75\\
\end{array}
\]}
Equivalently, use one \texttt{random.Random(0)} generator with sequential calls to \texttt{randrange(101)} for the unadjusted arrays and subtract $b_*^tG_ja_*$ from the $(0,0)$ entry exactly over $\mathbb Z$. Thus the printed integers specify the rational construction independently of any random-number implementation. Use the perturbed rational equations
\begin{equation}\label{eq13system}
 b^t(w_jv_j^t+\epsilon G_j)a=0,\quad
 \epsilon=(101^{50}+1)^{-1}.
\end{equation}
The reference persists. Fifteen simple real points persist in the disjoint monic-chart balls of sup radius $10^{-20}$ about the original points. Indeed original monic coefficient magnitudes are at most $154$, the largest absolute row sum of the inverse Jacobians is $587/60$ (one can also use a loose $10^9$ bound by Vandermonde cofactors), and $|G_{j,uv}|\le22574<10^6$. The Jacobian variation on those balls is less than $10^{-14}$ in maximum row-sum norm. The perturbation residual and derivative are below $10^{-80}$. Subtracting the system multiplied by the unperturbed inverse Jacobian is therefore a contraction mapping each closed ball to itself. The completeness of these points follows by the finite rank checks below.

The exact modular verifier is \texttt{stabilization\_budget13\_verify\_mod101.py}. We give the checks and the algebraic reason for each. Over $\mathbb F_{101}$ the perturbation parameter reduces to $1$. Eliminate $b$ by the six maximal quintic minors of a $6$-by-$5$ linear matrix in $a$. The affine quotient has a separating parameter $a_1$ with squarefree degree-fifteen polynomial, and $a_2$ polynomial in that parameter. The fixed lower-four-column minor of rows $(0,1,2,3)$ is invertible in the quotient; recovering monic $b$ by it satisfies all six original equations. Degree-four homogeneous evaluation in $a$ has rank fifteen, degree-three evaluation has rank ten, and the six degree-five minors have rank six among twenty-one monomials.

We recall the completeness argument for these tests. If $m$ distinct known projective points have evaluation rank $m$ in degree $d-1$, and the degree-$d$ tested homogeneous equations span all forms vanishing there, then there are no other common zeros. At a common zero some cardinal form in degree $d-1$ is nonzero: forms in the evaluation kernel vanish there, as is seen by multiplying them by a nonvanishing linear form. The products of this cardinal form by linear forms killing its designated point force equality with that point and kill every projective tangent. An invertible elimination minor recovers the other factor and kills its tangent directions. This proves simplicity of the original square systems. The fifteen points of \eqref{eq13system} over the residue field (after a finite extension) therefore lift by Hensel's lemma to an unramified extension, with the separating Vandermonde determinant a unit. The same rank lower bounds and cardinal argument prove completeness and simplicity in characteristic zero. The lifted isolated points are algebraic; through an algebraic closure they give the entire set, so the real points found above are all of them. Removing the rational reference gives a rational reduced algebra of fourteen real points. Trace pairings and modular pivots used below lift because their tested determinants are units. This is an exact rank certificate, not inference of completeness from approximate root finding.

For these fourteen points use affine normalizations $a_{i0}=b_{i0}=1$. Set $x_i=(a_{i1}+1,a_{i2})$, $y_i=(b_{i1}+14,b_{i2}-71,b_{i3}+154,b_{i4}-120)$. Let $U$ be the matrix of row products $a_i\otimes b_i$. In the rational algebra of the fourteen remaining points, choose a basis for the trace-orthogonal complement of its column span. Their evaluation rows are the five coordinates $z_i$. Thus
\begin{equation}\label{eq13triple}
 \sum_i (1,x_i)\otimes(1,y_i)\otimes z_i=0.
\end{equation}
Pair spaces are rational: write their evaluation columns in any rational algebra basis, since the evaluation matrix is a common invertible left factor. The certificate tests the ranks
\[
\begin{array}{c|ccccc}
 & U & X\!Y & X\!Z & Y\!Z & X\!Y\!Z\\ \hline
\text{rank} &9&8&7&11&13
\end{array}
\]
where concatenations denote matrices of row products, not ordinary matrix multiplication. The six independent equations give the upper bound on $U$ (independence also follows from finite complete intersection); $XY$ full, $YZ$ annihilated by $(1,X)$, and the sole triple relation give the indicated upper bounds except that on $XZ$, proved below. Within each of the three factor lists projective lines are distinct: coordinate-$0$/coordinate-$1$ has invertible denominator and squarefree characteristic polynomial of degree fourteen, by the verifier. Since $U$ with or without the reference has rank nine, there exist real $\lambda_i$ expressing the reference product as a linear combination of the other $a_i\otimes b_i$. In particular
\begin{equation}\label{eq13lambda}
 \sum_i\lambda_i=1,\quad \sum_i\lambda_ix_i=\sum_i\lambda_iy_i
 =\sum_i\lambda_i x_i\otimes y_i=0.
\end{equation}

\subsection{Quadratic residue form}
Let $\mathcal Z$ denote the finite complete intersection of the six $(1,1)$ equations in $\mathbb P^2\times\mathbb P^4$. The twisted Koszul resolution for $\mathcal O(3,1)$ gives a one-dimensional cokernel of evaluation on $\mathcal Z$. In fact the terms $\mathcal O(3-j,1-j)$ for $2\le j\le5$ are acyclic by the projective-space line-bundle cohomology and K\"unneth formula; $j=1$ has only $H^0$, and $j=6$, namely $\mathcal O(-3,-5)$, has only one-dimensional $H^6$. The latter has total degree zero in the resolution and no possible nonzero differential. Hence there is precisely one relation, up to scale,
\[
 \sum_{i=0}^{14}\omega_i f(a_i,b_i)=0\quad(f\text{ of bidegree }(3,1)).
\]
The verifier tests rank fourteen of these evaluation columns and that the trace-kernel weight polynomial is invertible modulo the squarefree degree-fifteen quotient at 101. The trace Gram and pivot determinants lift as above; thus every $\omega_i$ is nonzero in characteristic zero as well. This supplies a direct nonvanishing test without a separate residue nondegeneracy assumption.

Use homogeneous coordinates $A=a_0$, $X_1=a_1+a_0$, $X_2=a_2$ on $\mathbb P^2$; the reference is $[1,0,0]$. Let $Q_2$ be the space of quadratics vanishing there, with basis $(AX_1,AX_2,X_1^2,X_1X_2,X_2^2)$. The five functions $\omega_i Q_2(a_i)$ span the trace-kernel columns defining $z_i$: multiplying a member of $Q_2$ by any $a_j b_k$ gives a $(3,1)$ form zero at the reference. The five columns are independent, since a quadratic vanishing on the remaining fourteen and the reference would, after multiplication by $A$, contradict the injectivity of cubic evaluation on all fifteen points. This identifies the dual of the low $Z$ space with $Q_2$, up to an invertible basis change.

\subsection{The tensor and scalar absorption}
Take low dimensions $(2,4,5)$ and high dimensions $(11,7,8)$, respectively. For each high space prescribe its slices by a rational basis of the corresponding opposite low pair row space, all other entries zero. Call this tensor $B$. The precise $XZ$ dimension seven follows also directly from the residue identification: if $(f,g)\in Q_2^2$ annihilates all $x_i\otimes z_i$, the homogeneous cubic $X_1 f+X_2 g$ vanishes on all fifteen points (including the reference); it vanishes identically by the cubic evaluation test. Hence
\begin{equation}\label{eq13ann}
 (S_{XZ})^\perp=\{(X_2 h,-X_1 h): h\text{ homogeneous linear}\},
 \qquad S_{XZ}=\operatorname{span}_i x_i\otimes z_i .
\end{equation}
This also proves that every nonzero annihilator in the two-by-five dual space has matrix rank two.

The tensor is concise in its ambient $(13,11,13)$: the high slices are independent in their own low-low blocks, and a low coefficient functional killing the opposite mixed blocks must vanish on all the spanning low vectors by testing the high-slice pair basis. All these blocks have disjoint types. Choose high vectors $h_{Xi},h_{Yi},h_{Zi}$ by solving for the three mixed blocks in terms of the low pair rows. All these operations can be performed over the rational algebra defined by \eqref{eq13system}; choosing its power basis and free-coordinate kernels specifies rational row-space bases without requiring representations of real roots. The Laurent formula
\begin{equation}\label{eq13absorb}
 t^{-3}\sum_{i=1}^{14}
 (x_i+te+t^3h_{Xi})\otimes(y_i+te+t^3h_{Yi})
       \otimes(z_i+t\lambda_i e+t^3h_{Zi})
 \longrightarrow B\oplus e^{\otimes3}
\end{equation}
is valid over $\R$. The vanishing of the negative powers is exactly \eqref{eq13triple} and \eqref{eq13lambda}; the constant terms are the three chosen blocks and the unit scalar. Thus $\br_{\R} B\le14$ and $\br_{\R}(B\oplus D_w)\le13+s$ for arbitrary nonzero weights by scaling any one mode's disjoint axes and adjoining the others. Flattening in the first and third modes gives the matching augmented lower bound in both fields.

\subsection{Fourteen simple pair points in the full slice plane}
We prove $\br_{\C}B>13$. In the full first-mode slice plane $L$ of dimension thirteen, the low-low block is $S_{YZ}=\operatorname{span}\{y_i\otimes z_i\}$ of dimension eleven, and the two mixed blocks are controlled by the same low-$X$ functional. Products in $L$ are entirely low: two high factors would give a high-high block; one high factor would leave the opposite mixed block zero, forcing the controlling functional to be zero. On $\mathbb P^3_y\times\mathbb P^4_z$ the nine bilinear equations of $S_{YZ}$ have exactly fourteen simple pairs. The modular check giving this is the rank $56$ of the quartic maximal minors of their $9$-by-$4$ matrix in $z$, among $70$ degree-four monomials, and degree-three $z$ evaluation rank fourteen at the prescribed points. The fixed minor on rows $(0,1,4)$ and columns $(0,1,2)$ is invertible throughout the separating quotient. The cardinal-form argument above now proves characteristic-zero completeness and simplicity directly at the prescribed lifts. These assertions and all three projective separators are in the verifier.

At such a pair the affine Segre tangent intersects $L$ only radially. Indeed a high tangent variation with low functional $u$ produces in the mixed blocks high variations tensored with $y$ or $z$. Reading the entire high-$Z$ basis, which spans the low $XY$ space, forces $u(x_i)y_i$ to be proportional to the marked $y$ for every $i$. Distinct $y_i$ and the spanning $x_i$ remaining after removing one imply $u=0$. The low tangent is radial by simplicity. A divided difference of two coalescing normalized product matrices would otherwise give a nonradial tangent in $L$: in the affine factor charts the fixed row and column pivots read the factor differences, and quadratic cross terms are negligible. This argument has no rate assumption.

Suppose now $B_m\to B$ has ordinary length at most thirteen. Full first flattening rank forces exactly thirteen independent $YZ$ products, their pair spans converging to $L$. Normalize factors at nonzero local pivots, absorb scales into first coefficients, and take subsequences. Their thirteen limits are distinct pairs among the fourteen, missing one index $i_0$. Rescale limiting representatives as $y_i,z_i$ for $i\ne i_0$. The relation space among those thirteen limiting matrices has dimension two:
\[
 R_0=\operatorname{span}\{(x_{i,1}-x_{i_0,1})_i,
                           (x_{i,2}-x_{i_0,2})_i\}\subset\C^{13}.
\]
Indeed all fourteen $YZ$ products have rank eleven and their three relations are precisely $1,x_1,x_2$ by \eqref{eq13triple} and conciseness; removing one retains rank eleven since the relation $1$ is nonzero at that index.

\subsection{The missing-point obstruction at every scale}
Let $C_m$ be the $2$-by-$13$ matrix of low first coefficients. Its least singular value tends to infinity: otherwise a unit low functional with bounded coefficient rows has a nonzero limiting low first slice in the low-low pair space, but this slice of $B$ is purely mixed, a contradiction to conciseness. Every unit row in $\operatorname{row}C_m$ can thus be represented by a low functional tending to zero, and its limiting linear combination of pair products is zero. Consequently these row spaces converge to $R_0$. Choose bases $R_m\to R_0$ and write $C_m=G_m R_m$ with invertible two-square $G_m$, without conditioning assumptions.

Let $Y_m$ be the thirteen-by-four array of low $Y$ coordinates, tending to full column rank: otherwise a nonzero $Y$ functional vanished except possibly at $i_0$, and multiplying by the two $X$ functionals would contradict rank eight of the $XY$ columns. For any high $Y$ coordinate its sequence of normalized reads $d_m$ tends to zero. Write $d_m=Y_m\alpha_m+d'_m$ in the direct orthogonal decomposition with $E_m=(\operatorname{ran}Y_m)^\perp$, so $\alpha_m\to0$. Its first contribution to the low-$X$--high-$Y$--low-$Z$ block is $o(1)$, a contraction of the bounded low-low-low block by $\alpha_m$. The other is
\[
 (G_m\otimes I)\mathcal L_m(d'_m),\qquad
 \mathcal L_m(d)=\sum_{i\ne i_0}d_i R_m(:,i)\otimes z_{m,i}^{\rm low}.
\]
The limiting image is $S_{\rm sh}=\operatorname{span}_{i\ne i_0}
(x_i-x_{i_0})\otimes z_i$. Its annihilator is
\[
 S_{\rm sh}^\perp=\{(\ell_2 h',-\ell_1 h'): h'\text{ linear},\ h'(a_*)=0\},
 \quad \ell_j=X_j-x_{i_0,j} A.
\]
Indeed the corresponding cubic vanishes on the thirteen points, also on the omitted point by the two $\ell_j$ and on the reference by $Q_2$; cubic injectivity forces the polynomial identity. Coprimality of $\ell_1,\ell_2$ and evaluation at the reference give the displayed condition. Hence $S_{\rm sh}$ has dimension eight, and all its nonzero annihilators have matrix rank two. Projection onto $Z$ by any nonzero first functional is surjective for either $S_{\rm sh}$ or $S_{XZ}$, since failure would give a rank-one annihilator.

The limiting $\mathcal L_0$ kills $\operatorname{ran}Y_0$ by the relations, so its restriction to the nine-dimensional $E_0$ has rank eight. Choose eight-dimensional complements of its kernel there and transport them to $E_m$. Their $\mathcal L_m$ images $V_m$ converge to $S_{\rm sh}$. All seven actual high $Y$ slices, modulo $o(1)$, belong to a common space $J_m$ of dimension at most nine containing the eight-plane $L'_m=(G_m\otimes I)V_m$. Extend $J_m$ to dimension nine if needed. Take Grassmann limits $S_{XZ}\subset J$ and $L'\subset J$. Necessarily
\begin{equation}\label{eq13contradict}
 \dim(S_{XZ}\cap L')\ge7+8-9=6 .
\end{equation}

We show the opposite, for every condition-number regime. If the condition numbers of $G_m$ are bounded, normalize by scalars and take invertible limit $G$. Then $L'=(G\otimes I)S_{\rm sh}$. A nonzero common annihilator of $S_{XZ},L'$ would give, by \eqref{eq13ann}, equality of polynomial row spans
$\operatorname{span}\{h X_1,h X_2\}=\operatorname{span}\{h'\ell_1,h'\ell_2\}$
for nonzero linear $h,h'$. The greatest common divisors of the two spans are respectively $h,h'$, so they are proportional and the two pencils coincide. This is impossible since one pencil vanishes at the reference, the other at the distinct omitted point. Thus the annihilator intersection is zero and $\dim(S_{XZ}\cap L')=10-3-2=5$.

Otherwise use singular value decompositions and scalar normalization to write $G_m=U_m\operatorname{diag}(1,\delta_m)V'_m$, $\delta_m\to0$, with unitary limits. Surjectivity of every first-row projection of $S_{\rm sh}$ provides uniformly bounded right inverses on $(V'_m\otimes I)V_m$. Therefore $p\otimes Z\subset L'$ for $p=Ue_1$: apply the singular diagonal to a bounded preimage of any first row. This subspace has dimension five, and $S_{XZ}\cap(p\otimes Z)$ has dimension $7-5=2$ by surjectivity using a first read annihilating $p$. Since $L'$ has only three further dimensions, $\dim(S_{XZ}\cap L')\le2+3=5$ also in this case. Both contradict \eqref{eq13contradict}. Thus no length-thirteen complex degeneration exists, proving the rank statement without any condition-number or collision-rate hypothesis.

\subsection{Common concise limit and open failure}
Use fixed rational changes in the three low coordinates as listed and tested by the common-pivot section of the exact verifier. The first seven lexicographic columns of $XZ$ and the first eleven of $YZ$ are independent after these changes, and $XY$ spans all eight. Normalize each rational row basis to the identity on the indicated columns. Independently take the $13$-by-$2$ and $13$-by-$4$ integer arrays printed by that same script as $X',Y'$; use the five-column free-coordinate kernel of their pair transpose as $Z'$. Their triple relation is zero. Take seven and eleven dimensional subspaces of the $X'Z'$ and $Y'Z'$ row spaces, respectively, mapping isomorphically to the same first columns (the mod-101 pivots certify this), and their full $X'Y'$ space. They give a second rational one-high-block tensor of border rank at most thirteen, by the $t^{-1}$ variant of \eqref{eq13absorb} without new-axis terms.

Use low weights $(0,10)$, $(0,20,40,60)$, $(0,1,2,3,4)$ in the three modes. Their sums in $XZ$ and $YZ$ are strictly increasing lexicographically; every $XY$ column is selected so no ordering condition is needed there. Scale each low coordinate by a positive $t$ to its weight and each high coordinate by the negative weight of its designated pivot pair. Both tensors approach the same array $B_0$ of pivot entries one and zeros elsewhere. It is concise in format $(13,11,13)$ and all nonzero flattening singular values are at least one: distinct slices have disjoint supports and nonempty pivot entries (the first five $YZ$ pivots cover all $Z$ coordinates, and all $XY$ pivots cover $X,Y$). Thus $\br_{\R} B_0\le13$. For sufficiently small rational $t$ the first scaled tensor is at distance below $1/4$ from $B_0$. Every best border-rank-thirteen fit lies within $1/2$ of $B_0$ and is consequently concise in this ambient, by singular-value perturbation. The original distance is positive, since the rank bound is closed, but the augmented distance is zero for every $s,w$. Both distances are 1-Lipschitz in the old tensor with constants independent of $s,w$; perturbations smaller than half the positive original distance preserve strict inequality. A smaller fixed neighborhood retains the stated nearest-fit ranks. The exact matrices used in this common-limit normalization and their pivot verification are included in the script and supplementary proof, Part IV, Chapter 14, Section 6. This proves the theorem.

\section{A rational obstruction at budget fourteen}\label{real14}
\begin{thm}
A rational $14\times14\times14$ tensor has border rank 15 over both $\R$ and $\C$. Adjoining $s\ge1$ scalar terms on fresh axes of arbitrary nonzero weights gives border rank $14+s$. Every best border-rank-fourteen fit to the original tensor has full mode ranks. Strict decrease of distance holds throughout a common open neighborhood uniformly in the weights and their number.
\end{thm}
Here the pair equations recover more triples than the construction uses. We prove that every fourteen among all of them are independent. The certificate is \texttt{verify14.py}. We use zero-based indices and write $P(X,Y)$ for the matrix with rows $x_i\otimes y_i$, extending this notation to more factors.
\subsection{A rational perturbation of complementary cubics}
Let $v_j=(j^3,j^2,j,1)^t$ for $0\le j\le5$. List the three-element subsets of these indices lexicographically. Write $b_S$ for the column of descending coefficients of $\prod_{j\in S}(t-j)$ and $a_S=b_{S^c}$. From the rows $(b_S\otimes a_S)^t$ take numbers $0,1,5,14,18$. Find the kernel basis by ordinary leftmost pivots and identity on free variables in order. Clear denominators separately by their least common multiples and stack these eleven vectors as rows. Multiply on the left by the $6\times11$ matrix with row-major entries $(7^i\bmod10007)\bmod31$, $1\le i\le66$. Reshape its output rows in row-major order as $G_j$. We use
\[
 b^t(v_jv_j^t+10^{-30}G_j)a=0,\qquad ([a],[b])\in\mathbb P^3\times\mathbb P^3 .
\]
The five specified pairs persist exactly. In fact all twenty solutions are real and simple. At zero perturbation both cubics must together cover six roots, forcing the indicated factorizations. Normalize both leading coefficients to one. At each factorization the unperturbed derivative is, up to permutations, two three-square evaluation matrices on quadratics with rows multiplied by nonzero integers. The inverse has maximum row sum below $4000$ by cofactors (entries before row scaling are at most 25 and determinants have absolute value at least one). On the closed sup-norm ball of radius $10^{-10}$ in the six lower coefficients, the unperturbed derivative varies by at most $6\cdot25\cdot31\cdot10^{-10}$ in row sum. Since $|G_{j,uv}|\le6330$ and coefficients are bounded by 100, the perturbation and its derivative have norms below $10^{-20}$. Subtraction of the system multiplied by the fixed inverse derivative therefore contracts each ball into itself, giving twenty simple real solutions. Completeness follows also from the modular argument below.

Use pair zero as reference $(a_*,b_*)$ and discard the four other specified pairs. On the remaining fifteen solutions form $U$ with rows $(a_i\otimes b_i)^t$ and let $X,Y$ use $a_i-a_*,b_i-b_*$ with leading zeros dropped. In the rational algebra of functions on this finite reduced set choose five elements spanning the trace-orthogonal complement of the columns of $U$. Write their evaluations as $Z$. Over a splitting field the trace is summation, so $U^tZ=0$. The pair row spaces are rational since their evaluation matrices in any rational algebra basis have rational entries and the same row spaces. In particular
\[
 \sum_{i=1}^{15}x_i\otimes y_i\otimes z_i=0 .
\]
The checks below certify the following ranks:
\[
\begin{array}{c|c}
 U\text{ with or without reference row}&10\\
 (\mathbf1,X),(\mathbf1,Y),Z&4,4,5\\
 P(X,Y),P(X,Z),P(Y,Z)&9,11,11\\
 P(X,Y,Z)&14
\end{array}
\]
The six independent equations bound the first rank, the columns of $(\mathbf1,Y)$ annihilate $P(X,Z)$ and likewise with $X,Y$ interchanged, and the triple relation gives the last upper bound. Within each mode the fifteen rows are nonzero and pairwise projectively distinct.

\subsection{The residual twenty-one triples}
On $\mathbb P^2\times\mathbb P^2\times\mathbb P^4$ impose the four bilinear equations from each of the kernels of $P(X,Z)$ and $P(Y,Z)$ in the corresponding pair. The checks give exactly 36 simple solutions, including the fifteen prescribed ones. We call the remaining 21 residual. Their triple products have rank at least 20.

Here are details of the checks and their passage to characteristic zero. Work at each of $617,569,647$. In the first system eliminate $b$ by maximal minors of the six-by-four matrix in $a$. In the second eliminate $x,y$ separately by maximal minors of the two four-by-three matrices in $z$. The two tests are
\[
\begin{array}{c|rrrr}
 &\#\text{points}&d&\text{rank of degree }d\text{ multiples}&
 \text{evaluation rank in degree }d-1\\ \hline
 a&20&4&15\ (35\text{ columns})&20\\
 z&36&6&174\ (210\text{ columns})&36
\end{array}
\]
For precision, the program uses the power basis of a squarefree univariate quotient of the displayed point count as degree. Two linear coordinates are $1,T$ there. Each eliminated factor has leading coordinate one and is recovered by a square minor invertible throughout the quotient. All equations are checked by substitution. The multiplication matrices used to propose the solutions require no assumption of completeness. The first quotient uses $a_1$ as parameter, distinguishing the five fixed labels. Restricting to the other fifteen factors gives the algebra used to compute $Z$ by applying the inverse trace Gram matrix to a basis of the ordinary transpose kernel. Projective separation is tested by a coordinate ratio with squarefree characteristic polynomial of degree fifteen. For the second quotient the program identifies the prescribed subset by dividing out the characteristic polynomial of the same parameter evaluated on the prescribed $z$ rows.

Indeed the degree-$d$ multiples span all forms vanishing on the listed points by the two ranks. At any common zero some degree-$(d-1)$ cardinal form is nonzero, since otherwise one could subtract the interpolant of a nonvanishing form and multiply by a nonvanishing linear form. Multiplying this cardinal form by all linear forms killing its designated point forces equality with that point and kills every projective tangent. The invertible elimination minors recover the remaining lines and kill their tangents. Thus the original square systems have invertible affine Jacobians. Over an unramified extension of the corresponding $p$-adic field all points lift uniquely by Hensel's lemma. The same rank lower bounds and cardinal argument apply to the lifts, proving completeness also in characteristic zero. More explicitly, after the first lift the fifteen remaining points admit an integral power basis in their separating coordinate by the unit Vandermonde determinant. The trace Gram matrix and kernel pivots remain units in determinant, so one can lift the same basis construction and pair equations for the second test. The lifts are isolated and hence algebraic over $\Q$ for the rational systems. Basis choices for $Z$ at different primes merely change rational projective coordinates in characteristic zero.

Frobenius permutes the lifts as on reduction by uniqueness. The cycle lengths, obtained by factoring the two relevant squarefree polynomials, are
\[
\begin{array}{c|cc}
 p&\text{prescribed}&\text{residual}\\ \hline
617&15&21\\
569&1,1,13&1,3,17\\
647&1,1,13&1,2,3,15
\end{array}
\]
The residual Galois group is transitive and contains a 17-cycle by cubing. A nontrivial block system would have block size and count at most seven, incompatible with order 17. The group contains a transposition by the fifteenth power at 647. Its conjugates form the edges of a connected graph by primitivity, hence generate the symmetric group. Even fixing the prescribed points individually leaves the entire symmetric group on the residual points: this subgroup has normal image, and the 195th power at 647 fixes all prescribed points and still gives a transposition.

Any subset of at most fourteen prescribed products is independent by the sole relation. Extend it to fourteen independent products using residual ones, possible by their rank. The preceding symmetry allows any residual subset of the same size. Thus every fourteen of the 36 products are independent.

\subsection{Excluding fourteen terms and absorbing a scalar}
Take low dimensions $3,3,5$ and high dimensions $11,11,9$. In each mode use a basis of the opposite pair row space as the high slices supported in the low-low block. Set all other entries to zero and denote the tensor by $C$. High slices are independent. A relation on low slices forces its coefficient functional to kill all prescribed low rows of that mode by contracting an entire pair space. Thus either of the two mixed blocks detects all low coefficients, and the tensor is concise by disjoint block types.

In a length-fourteen degeneration all three factor matrices are eventually invertible. The pair spans converge to the corresponding slice spaces. A limiting triple of factor lines is entirely low: high-high blocks vanish, and a pair with exactly one high component would have just one nonzero mixed block. The low pair conditions give one of the 36 triples.

At any such triple $(x,y,z)$, high variations $v_X,v_Y$ give mixed blocks $v_X\otimes y,x\otimes v_Y$ in the first pair space arising from a common coefficient functional $u$ on the third low space. Evaluating on linear combinations of high slices representing the prescribed pair rows gives $u(z_j)y_j$ proportional to $y$ for every $j$. At most one $y_j$ is proportional to $y$. The triple relation contracted with $u$ forces even that exceptional coefficient to vanish. Thus $u=0$ and both high variations vanish. Cycling the modes proves the assertion for all high parts. The low tangents vanish by simplicity. Two triples coalescing would give a nonzero simultaneous tangent upon dividing differences of affine representatives by their joint norm and taking a subsequence. Consequently the fourteen limits are distinct and independent. Their span is entirely low and cannot contain $C$, a contradiction.

Solve $U^t\lambda=a_*\otimes b_*$ and express each mixed block by the prescribed pair rows with high vectors as coefficients, for instance $C_{LLH}=\sum_i x_i\otimes y_i\otimes h_{Zi}$. With $e$ a new axis in each mode,
\[
 t^{-3}\sum_{i=1}^{15}
 (x_i+t e+t^3h_{Xi})\otimes
 (y_i+t e+t^3h_{Yi})\otimes
 (z_i+t\lambda_i e+t^3h_{Zi})
 \longrightarrow C\oplus e^{\otimes3}.
\]
Indeed $Z^t$ kills the constant, linear and mixed columns of translated evaluations, and $\lambda$ evaluates them at the reference. Thus all negative powers cancel and $\sum_i\lambda_i=1$. Projection, rescaling, adjoining further terms and flattening give the asserted ranks.

\subsection{A common concise limit}
For a second system use two $14\times3$ matrices with row-major entries $(q^i\bmod10007)\bmod31$, $1\le i\le42$, for $q=17,19$ respectively. Use as third matrix a basis for the transpose kernel of their pair matrix. The pair ranks are $9,11,11$ by the checks and the triple relation from this kernel. Hence the associated mixed tensor has real border rank at most fourteen by the same expansion without $e$, replacing $t^3$ by $t$ and the prefactor by $t^{-1}$.

In both systems multiply the low rows of dimension $d$ on the right by the $d$-square matrix with row-major entries $(7^i\bmod10007)\bmod10$, $1\le i\le d^2$. Use low weights $(0,1,3)$ in the first two modes and $(0,1,2,3,4)$ in the third. Select every column for the first pair and columns of weight sum at most four for the other pairs, of row lengths $5,4,2$. The changes are invertible and these columns independent by the checks, choosing rational kernel bases lifting the tested pivots at 617. For each pair take the unique row-space basis restricting to the identity on the selected columns in lexicographic order. These are rational high slices.

Scale each low axis by $t$ to its weight and each high axis by $t$ to the negative sum for its designated pair. At zero only the designated entries survive since every unselected weight is strictly higher. This common limit $C_0$ has real border rank at most fourteen and disjoint nonempty slices in each mode, hence least flattening singular values at least one. For sufficiently small positive rational $t$ the transformed first tensor lies within $1/4$ of $C_0$. Every best border-rank-fourteen fit is then within $1/2$ of $C_0$ and has full mode ranks. The original positive distance drops to zero after augmentation. Perturbing by less than half the smaller of the two positive distances preserves strict improvement uniformly by the triangle inequality.

\subsection{Exact entries without finding algebraic roots}
The file \texttt{Tensor14.tsv} records ordered indices starting at zero and reduced numerator and denominator. Omitted entries vanish. Here is the precise basis choice in \texttt{gen14table.py}. It provides an alternative to the first system's modular pivot lift. Run the generator with Python 3, NumPy, SymPy and python-flint. The separate \texttt{verify14.py} needs just NumPy and SymPy.

Form the 15 maximal minors in $a$ over $\Q$ as coefficient rows in lexicographically ordered nondecreasing quartic index tuples. Let $V$ be the right kernel basis with leftmost pivots and identity on the free rows. Its column space is spanned by the twenty quartic evaluation vectors, by the ranks already proved. For $0\le j<4$ let $U_j$ read the rows indexed by cubic tuples with $j$ inserted and sorted, in cubic tuple order. Then $U_0$ is invertible by cubic interpolation. In the basis of evaluation vectors expressed in $V$ coordinates, $U_0^{-1}U_j$ acts diagonally with entries $a_j$ since $a_0=1$.

Take the five fixed cubic evaluation vectors in the listed order, apply $U_0^{-1}$, and extend to a basis with the first independent coordinate vectors in order. Quotient by the first five vectors, obtaining four operators $A_j$ on fifteen coordinates. Compute the commuting operators $B_j$ for $b$ by cofactors of the first three equations in $b$, dividing by the leading cofactor. Invertibility and all six equations are checked exactly.

Let $v$ be the all-ones column. The generator checks independence of $A_1^i v$ for $0\le i<15$, so every eigencomponent of $v$ is nonzero. Use the free-coordinate kernel basis $L$ of the transpose of the matrix with columns $A_j B_k v$ in lexicographic order. If $P$ maps these coordinates to a simultaneous diagonal basis, then
\[
 Z=\operatorname{diag}(Pv)P^{-t}L
\]
is a valid trace-orthogonal basis, by direct multiplication with $U^t$. In particular the row space of the pair with $X$ is obtained by horizontally stacking $(A_j-a_{*,j}I)^tL$ for $1\le j\le3$, since a common invertible left factor is immaterial. Similarly use $B$ for $Y$. Apply the stated low changes and normalize on the selected columns, checking both identities over $\Q$.

For the largest absolute nonpivot coefficient $H$ use $t=10^{-m}$ with $m$ the larger of nine and three plus the decimal digit count of $\lfloor H\rfloor$. The 88 possible nonpivot entries each have magnitude below $1/100$, giving norm error below $1/4$ as required. The supplied table has $m=9$ and 119 nonzero entries. Run \texttt{checktable.py} for an independent modular reconstruction at all three primes. It uses linear solves in place of cofactors.

\section{A quantitative theorem for any starting budget}
Call a tensor Tucker feasible when all three flattening ranks are at most $k$. Suppose $0<\gamma,\tau\le1$ and assume the following condition:
\begin{quote}
Every Tucker feasible $B$ with $\norm{T-B}^2\le d^2+\tau$ has a contraction by a unit covector in some mode with $k$th singular value at least $\gamma$.
\end{quote}
Only two strong modes are needed. For example a fixed unit contraction of $T$ with $k$th singular value at least $\sqrt{d^2+\tau}+\gamma$ suffices by perturbation. Set
\[
 L=2+\lceil\norm T\rceil,\quad
 H=\left\lceil10^6( N+s+k+L+\gamma^{-1}+\tau^{-1})\right\rceil .
\]
\begin{thm}\label{general}
For every $k\ge1$ under the displayed condition all conclusions of Theorem~\ref{main} concerning fits and sublevels hold with
\[
 M_0=H^{1200},\qquad \eta=H^{-500},\qquad K=H^{300}.
\]
These numbers have polynomial bit length given rational margins and rational data.
\end{thm}
\begin{proof}
We give deliberately loose explicit powers. Throughout $h\le L$ and $\norm C\le2L$. In each flattening of $Y$ take the new rows and the $s$ columns indexed by matching pairs of new coordinates. Their square block is $MI+E$, $\norm E\le h$. Adjoining the old rows and old-old columns yields a matrix of rank at most $r$. Its Schur complement has rank at most $k$ and differs from the old flattening by at most $2h^2/M$. Projecting $C$ successively onto its leading $k$ left singular spaces in each mode therefore gives $B$ with
\[
 \norm{C-B}\le6h^2/M,\qquad \norm{T-B}^2\le d^2+\tau.
\]
Here projections in distinct modes commute and are contractive. The hypothesis gives a contraction of $C$ with $k$th singular value at least $\gamma/2$. Relabel the contracted mode third. Choose fixed orthonormal row and column compressions to the leading $k$ directions of this old matrix, appending all new axes. The resulting $k$-square old minor has inverse norm at most $2/\gamma$. Locally keep the choices fixed, allowing $4/\gamma$. All estimates below use operator norm for maps and Frobenius norm for arrays.

\paragraph{Rescaling.}
Multiply every new coordinate by $M^{-1/3}$ in each mode to obtain $Z$. Its distance from $Z_0=j_1(C)$ is $b\le M^{-1/3}h\le H^{-399}$. The old block need not itself be feasible.

\paragraph{Spectral selection.}
Contract $Z$ with the chosen old covector extended by ones, and with the purely new covector of entries $1,\ldots,s$. Write $P,Q$ for the two compressed square matrices, $P_f$ for the first before compression, and $U,V$ for the left and right compression maps so $P=UP_f V$. At $Z_0$ the quotient $QP^{-1}$ is $D=\operatorname{diag}(0_k,1,\ldots,s)$. Each matrix changes by at most $H^2 b$, and $\norm{P^{-1}}\le H^2$ by the inverse perturbation series. Hence
\[
 \norm{QP^{-1}-D}\le H^6 b,\qquad
 \norm{P_f V P^{-1}-(P_f V P^{-1})_0}\le H^{10} b.
\]
The second estimate follows by the inverse difference formula, using $\norm{(P_f)_0}\le H^2$. The circle of radius $1/3$ about each $i$ gives a rank-one spectral projector $E_i$ changing by at most $H^8 b$ by the resolvent identity (resolvent norms at most six). For real inputs the circles give real projectors. Apply
\[
 F_i=P_f V P^{-1} E_i U
\]
in mode one to $Z$ to obtain $A_i$. At the center this selects precisely the $i$th diagonal term. The preceding bounds and $\norm{Z_0}\le H^2$ give $\norm{A_i-e_i^{\otimes3}}\le H^{20}b$.

For an actual length-$r$ decomposition invertibility of $P$ forces both compressed factor matrices invertible and every first contraction coefficient nonzero. In those bases $P,Q$ have diagonal middle factors. Thus $QP^{-1}$ is diagonalized by the compressed first factors, and $P_f V P^{-1}$ lifts them back to the full first factors. Each $A_i$ is one actual term. The same reasoning with transposes handles the second mode. The remaining tensor $J=Z-\sum A_i$ has ordinary rank at most $k$; passage to ordinary approximants gives border rank at most $k$ and nonzero product $A_i$ on the closure.

In each of the first two modes the remaining factors lie in the lifted zero cluster, with ratio of new to old norms at most $H^{25}b$. Indeed the sum of simple projectors differs from the new projection by at most $H^9b$, the lift has norm at most $H^5$ and is a right inverse of compression, and its central value is block diagonal. The same graph containment passes to $J$ by continuity. On overlaps two choices of mode pair share a mode. In any actual decomposition only the selected term has its line there near axis $i$; all others are near different axes or the old space. Hence selections agree, also on the closure by density. This proves continuity without choosing singular vectors continuously.

\paragraph{Estimates after undoing the scaling.}
Let $G$ be the restored $J$, $X$ its old block, and write the restored terms as $c_i\bigotimes_{\ell=1}^3(e_i+v_{i\ell})$ with zero axial component in $v_{i\ell}$. Reading diagonal entries and fibers gives
\[
 |c_i/M-1|\le H^{20} b,\quad
 v=\max\norm{v_{i\ell}}\le H^{22} b,\quad
 \max\norm{(v_{i\ell})_{\rm old}}\le H^{22}bM^{-1/3}.
\]
The two graph slopes of $G$ are at most $H^{25}h$. Initially $\norm X\le H^2$ by the bound on $J$. The old-old-new block of $G$ has norm at most $h+2sM(H^{22}bM^{-1/3})^2\le2h$. For each third-mode block, applying either or both graph maps to its old-old part recovers all remaining blocks. Consequently each block with $j=1,2,3$ new indices has norm at most $H^{55}h^j$.

Read fibers with two indices $i$ and third index different, in each mode. Other added terms have at least two off-axis factors. Since $M/2\le |c_i|\le2M$, this gives
\[
 Mv/2\le h+4H^{55}(h^2+h^3)+4sMv^2 .
\]
Absorbing the last term gives $Mv\le H^{60}h$. The diagonal entries then give $|c_i-M|\le H^{60}h$ by the same bounds with $2sMv^3$ for other terms. Thus
\[
 \norm{C-X}\le 2sM v^3\le H^{183}h^3/M^2.
\]
Expanding the old squared residual using $\norm{T-C}\le L$ costs at most $H^{186}h^3/M^2\le h^2/2$. This proves the extraction and loss estimates. The embedded fits give the opposite inequality for the infimum. At equality $h=0$ forces $Y=j_M(X)$. Conversely embedding preserves both kinds of feasibility. This proves both optimizer assertions.

\paragraph{The path.}
Let $D_t$ multiply new coordinates by $t$ and fix old ones. For $0\le t\le1$ take
\[
 Y(t)=D_t^{\otimes3}G+\sum_i(M+t(c_i-M))
 \bigotimes_{\ell=1}^3(e_i+t v_{i\ell}).
\]
This path goes from $j_M(X)$ to $Y$, preserves the respective rank bound by subadditivity and fixes all embedded fits. Its definition uses only the selected tensors and their diagonal fibers.

Outside the old block write the error as $tV+R(t)$, separating its linear part. Each higher term from $G$ has at least two new indices. Each from the added terms includes two variations, counting a coefficient change as one. Expanding the at most sixteen terms per summand with the bounds just obtained gives
\[
 \norm{R'(t)}\le H^{130}th^2,\qquad
 \norm{(Y(t)_{\rm old})'}\le H^{190}t^2 h^3/M^2 .
\]
For example the quadratic added terms are bounded coefficientwise by $H^{120}h^2/M$, and further factors $v$ are below one. The old block uses three variations. Since $h\le\sqrt{2\eta}$ by the loss bound and $|\norm V-h|\le H^{130}h^2$, differentiation gives
\[
 \frac{d}{dt}\norm{Y(t)-S_M}^2\ge2t\norm V^2-H^{200}th^3\ge th^2 .
\]
Here the old residual is bounded by $H^3$ throughout. Reversing the path proves the strong deformation retraction.
\end{proof}
\section{Removing the margins at rank two}
\begin{proof}[Proof of Theorem~\ref{main}]
Choose a nonzero two-row, two-column minor of some flattening of $T$ and write $a$ for its absolute value. Such a minor exists by the rank assumption. Let
\[
 \mu=a/(4L),\qquad \tau=\min(1,\mu^2/(2N)),\qquad
 \sigma=\min(1,\mu^2/(16NL)).
\]
Write $d_1$ for distance to rank at most one. A nearest such tensor has norm at most $2L$; expanding the minor difference one column at a time gives $d_1\ge\mu$. Adding the largest coordinate of the residual as a second product gives $d^2\le d_1^2(1-1/N)$. Thus any Tucker feasible $B$ in the stated window is at distance at least $\mu^2/(4NL)$ from rank at most one, since
$d_1^2-\norm{T-B}^2\ge\mu^2/(2N)$ and the sum of the two distances is at most $2L$.
At least two mode flattenings of $B$ have second singular value at least $\sigma$. Otherwise projecting the two weak modes onto their leading lines gives rank at most one with error at most $2\sigma$.

Compress these strong modes isometrically to their two-dimensional supports. Write $p$ for the third dimension and $A(x)$ for the resulting matrix contraction. Put $U=2L$ so $\norm B\le U$. We show that
\[
 \max_{\norm x=1}|\det A(x)|\ge \sigma^3/(100p^2 U).
\]

Indeed choose a coordinate slice with largest singular value $\xi\ge\sigma/\sqrt{2p}$ by averaging squared Frobenius norms. By orthogonal or unitary changes write it as $\operatorname{diag}(\xi,m)$. Let $a',b',c',d'$ be the four coefficient vectors in row order and $D$ the determinant maximum. Since $\xi$ is maximal, $|a'_j|\le\xi$, while $m\le D/\xi$. Polarization against coordinate vectors gives
\[
 |\xi d'_j+m a'_j|\le2D,\qquad
 \norm{d'}\le3\sqrt p\,D/\xi\le3\sqrt{2}\,pD/\sigma.
\]
If the claimed bound fails this is below $\sigma^2/(10U)$. Both $\norm{b'}$ and $\norm{c'}$ are then at least $0.9\sigma$ by the two mode bounds. Bisect the normalized representing vectors of these two linear forms after phase alignment to get a unit $x$ with
$|b'(x)c'(x)|\ge\norm{b'}\norm{c'}/2$. This contradicts $|b'(x)c'(x)|\le D+U\norm{d'}$. Hence we may take $\gamma=\sigma^3/(100N^2 U^2)$ by dividing the determinant bound by the largest singular value. Theorem~\ref{general} applies. All powers are absolute constants and a nonzero rational minor has polynomial bit length. The ceiling in $L$ is computable by integer comparison.
\end{proof}

\section{A safe range and the remaining gap}\label{safe}
Define $k_F$ as the least starting budget at which distance preservation can fail for arbitrarily large weights, with a fixed input and fixed number of added axes, assuming all original best border fits have all three mode ranks equal to the budget. We allow arbitrary three-way formats. This definition concerns the metric assertion alone.
\begin{thm}
Under this full-mode hypothesis stabilization holds at budget three over both fields, including the extraction and sublevel conclusions for some sufficiently large threshold and some positive window. In particular
\[
 4\le k_{\C},k_{\R}\le14.
\]
Section~\ref{real14} supplies the full-mode upper bounds; Theorem~\ref{metric6full} below raises both lower bounds to seven.
\end{thm}
\begin{proof}
At budget one a best nonzero product always has a nonzero contraction and the Tucker condition of Theorem~\ref{general} follows by compactness. At budget two the proof of Theorem~\ref{main} works for arbitrary entries: rationality is used only for bit complexity. Consider budget three. We show that for some fixed $\gamma,\eta>0$ and all sufficiently large $M$, every augmented border-feasible array in the window $d^2+\eta$ has old block $C$ admitting a unit contraction of third singular value at least $\gamma$. This suffices: the proof of Theorem~\ref{general} from the compression onward uses only this conclusion, and one may decrease the window and increase the threshold.

Otherwise take $M\to\infty$ and squared losses at most $d^2+o(1)$ with maximal such singular value tending to zero. Passing to a subsequence and rescaling new axes by $M^{-1/3}$ gives a limit $B\oplus\mathcal D_s$ of border rank at most $3+s$, where $\mathcal D_s=\sum_i e_i^{\otimes3}$. Indeed the old blocks are bounded and the off-block errors shrink to zero. Thus $\norm{T-B}\le d$, the three mode ranks are at most three, and no contraction has rank three. Work in the actual mode images of $B$.

\paragraph{Deficient modes.}
If a mode rank is at most one, matrix decomposition suffices. If two are at most two, the remaining slices fit in a hyperplane of $2$-by-$2$ matrices. Every such hyperplane is spanned by three products: reduce the normal by invertible row and column operations to a coordinate or the identity. In the latter case take the two off-diagonal units and $(1,1)^t(1,-1)$.

 In format $2\times3\times3$ the pencil is singular. It has a rank-two slice, since a linear space of rank-at-most-one matrices has a common left or right line (take pairwise sums). Normalize this slice to $\operatorname{diag}(1,1,0)$. Write the other as $\left(\begin{smallmatrix}A&u\\v^t&c\end{smallmatrix}\right)$. The determinant coefficients give $c=0$, $v^tu=v^tAu=0$. Both $u,v$ are nonzero by the mode ranks.
Change the first two coordinates by similarity and scale the last coordinates to get $u=e_1$, $v=e_2$, so $A_{21}=0$. The pencil is
\[
 \begin{pmatrix}x+ay&by&y\\0&x+cy&0\\0&y&0\end{pmatrix}.
\]
Replace entry $(3,1)$ by $\epsilon(x+fy)$ with $f\ne c$. The determinant is $-\epsilon y(x+cy)(x+fy)$. Three distinct projective roots over the ground field give a length-three decomposition: take an invertible slice as denominator and diagonalize the quotient by its simple eigenvalues. Thus $B$ has border rank at most three. In each deficient case this makes $B$ a minimizing border fit, contrary to the hypothesis.

\paragraph{Three full modes.}
The augmented limit now has all three mode ranks $3+s$ in its compressed spaces. Choose length-$(3+s)$ approximants there by projection. Their factor matrices are invertible, and in the first two modes their product pairs span the slice planes converging to $W\oplus\operatorname{span}\{e_ie_i^t\}$, where $W$ is the old slice space. If $W$ contained no product, the only limiting product lines would be the $s$ new coordinate squares. No two can coalesce at such a square, since its normalized tangent is supported on off-diagonal entries in its row and column and the limiting plane contains none of those directions. Indeed, in a product chart normalize both factor pivots to one; the row and column reads bound the factor differences by the product difference. Dividing the difference of two coalescing product matrices by its norm gives a nonzero limit in the product tangent and in the limiting plane. This contradicts the missing tangent directions. Thus $W$ contains a product.

Normalize that product to $E_{11}$. All matrices $P$ in $W$ are singular, and the determinant of $P+tE_{11}$ shows the lower-right two-square blocks have rank at most one. Up to transpose and basis changes the last row of $P$ therefore has form $(g,0,0)$ with $g$ a nonzero linear form by conciseness. Expanding the determinant forces the upper-right two-square block to have rank at most one identically. A common right line there would contradict column conciseness, so there is a common left line. After another row change $W$ is supported on the first row and column.

The two entries below the corner are independent linear forms in the three slice variables by row conciseness. Some entry of the first row lies outside their span, since the slice space has dimension three. Contracting the column mode with a vector whose first coordinate is nonzero and whose first-row combination lies outside that span gives rank three. Both conditions are nonempty open linear nonvanishings over an infinite field. This is the final contradiction.
\end{proof}

\subsection{Cancellation at budget six and a generic metric theorem}\label{cancel6new}
\begin{thm}[Scalar cancellation at budget six]\label{cancel6}
Let $F=\R$ or $\C$, let $B$ be any finite three-way tensor, and let $D_s$ be $s\ge1$ nonzero disjoint scalar summands. Then
\[
 \br_F(B\oplus D_s)\le6+s\quad\Longrightarrow\quad\br_F(B)\le6 .
\]
Hence $\br_F(B\oplus D_s)=\br_F(B)+s$ whenever $\br_F(B)\le7$.
\end{thm}
\begin{proof}
The proof files are Part I (\emph{Preliminary Reductions}) and Part II (\emph{Supplementary Proofs}, S01). They contain all branch proofs and finite certificates. Normalize the scalar weights. Choose a counterexample of maximal sum of old mode ranks and then minimal $s$. Flattenings bound each old mode rank by six. The inherited promotion and deletion lemmas in the companion's preliminary reductions rule out two full modes, and reduce a no-full witness to a constant-line binary quotient. All such quotients are eliminated by the regular split, nonsplit and repeated-root binary pencil constructions and the remaining rank-one-mode two-reserve construction. If one mode is full, the limiting spans have dimensions $(m,n,p)$ with $m\ge n$ and $m,n,p\le2$. The $p=2$ and nonconstant $p=1$ cases are excluded via the pair-space and singleton constructions. In the remaining constant-line case the quotient is zero, a product, full binary, or a permutation of $(1,2,2)$. The zero and full binary cases are excluded by deletion and read transfer. The last rank-one-mode cases reduce to the deficient-mode and three-map constructions; the product cases use stack ranks three and four (or an incident map of rank three). Each exact reduction and construction is supplied in the companion. Thus all maximal witnesses are excluded. Additivity for border rank seven follows by integrality and subadditivity, and for lower ranks by the preceding theorem.
\end{proof}

\begin{thm}[Full-mode metric stabilization at budget six]\label{metric6full}
Under the full-mode best-fit hypothesis of Section~\ref{safe}, exact distance and complete ordinary and border optimizer-set stabilization holds at budget six, for every fixed $s$ and all sufficiently large $M$, over both fields. In particular
\[
\boxed{7\le k_{\R}\le14,\qquad 7\le k_{\C}\le14.}
\]
\end{thm}
\begin{proof}
Part II, S52, supplies the exact 111-obstruction rank-gap proof and its rational highest-weight certificates, using the canonical normal identities in S47--S50. For a sequence of offending augmented fits, rescale the new axes and use Theorem~\ref{cancel6} to obtain an old best-fit limit of full mode ranks six. The preliminary reductions in Part I select all singleton added axes or reduce the alternative to the canonical square-zero attachment. In the latter case the compatible radical subspace gives a six-direction obstruction. The exact rank gap forces the double-high displacement modulo shear, and then the triple-high displacement, to be $O(h^2 M^{-2/3})$, where $h$ is the error outside the old block. The old block is therefore within this distance of a border-rank-six array, including the ambient support graph lift. For bounded old blocks and arbitrary fixed residual length the resulting squared-loss estimate is $\|T-X\|^2+h^2/2$ for sufficiently large weights, exactly as in the singleton case. At $h=0$, Theorem~\ref{cancel6} and ordinary scalar substitution give the embedded optimizers. Border fits with $h>0$ can be approximated by ordinary fits to $o(h^2)$, preserving the strict margin. The companion gives the deterministic algebraic proof and constants along each limiting sequence; no small-residual, genericity, or uniqueness assumption is needed. The example in Section~\ref{real14} supplies the upper bounds.
\end{proof}

\begin{thm}[Generic metric stabilization]\label{genericmetric}
Suppose $d_1,d_2\ge6$ after permutation, with $d_3$ arbitrary. There is a semialgebraic exceptional target set independent of $s$, of positive real codimension. If all $d_i\ge6$, its codimension is at least $\min(56,\min_i(d_i-5))$ over $\R$ and twice that over $\C$. Outside the set, for each fixed $s$, sufficiently large real $M$ gives exact stabilization of the distance and both optimizer sets, in the sense of Section~1.
\end{thm}
\begin{proof}
First suppose all $d_i\ge6$. The metric sections S45--S48 of Part II give the canonical attachment normal equations, tangent-space certificate and generic deficiency reduction. The attached-centre orbit has dimension at most $80$ in its three six-dimensional mode spaces, whereas the intrinsic tangent span has dimension $136$. Allowing the mode spaces to vary adds the same Grassmannian dimension to both numbers. Proximal residuals annihilate the tangent span; the target-centre incidence projection therefore has codimension at least $136-80=56$ (twice this in complex real dimension). Outside this exceptional locus the attachment alternatives are excluded, the diagonal axes are selected, and the quantitative deletion loss estimate gives exact stabilization. Zero loss also follows from Theorem~\ref{cancel6}. The companion supplies the incidence argument and the relative-error approximation step. Deficient best fits contribute a second exceptional set: for a best fit of mode rank $a<6$, a limiting six-plane of opposite product spans supplies $(d_i-a)(6-a)$ feasible directions transverse to the rank stratum. Nearest-point orthogonality and semialgebraic fiber dimension give codimension at least $\min_i(d_i-5)$ (doubled over $\C$). Exclude their union to remove the full-mode hypothesis. When the third dimension is $d<6$, S51 lifts the paired action to its limiting opposite-product slice plane and reduces every attached limit to a projection of the canonical center. The deficient and projected-center incidences have positive codimension (the latter impossible for $d=1$, at least 16 for $d=2$, and at least $14(d-2)$ for $3\le d<6$ over $\R$, doubled over $\C$). This gives the asserted two-large-mode range.
\end{proof}

\section{Cancellation at budget seven for a regular six-square pair}\label{regularseven}
\begin{thm}
Let $B$ have actual mode ranks six in two modes and suppose contraction in the third gives an invertible matrix in these two six-dimensional supports. For either field and arbitrary nonzero disjoint scalar summands,
\[
 \br_F(B\oplus D_w)\le7+s\quad\Longrightarrow\quad\br_F B\le7.
\]
No condition on the third old mode rank other than that forced by the augmented bound is imposed.
\end{thm}

We use the following two already proved structural ingredients, with exact statements recalled here to specify their use. First, for a regular normalized square pair of size $m$ at length $m+s+1$, a noncommuting limit family cannot occur in a minimal scalar-absorption witness with all limiting product factor lines old. The proof completes the rectangular decomposition to a commuting diagonal extension of size $m+s+1$ and selects a cluster of at most two terms giving a new diagonal square. Two products with old projective limits cannot give a new-new entry even upon coalescing: dividing their difference by the factor-difference scale yields only a tangent with one old factor. The same exclusion works if just one matrix-mode list remains wholly old using the bounded-denominator version. These are Part II, S11--S12 (including proofs). Second, smaller real-character local commuting families of sizes at most three have border rank at most their size, size four at most five, and size five of slice dimension at most six at most six (Parts I and II, S13). The square-size terminology refers to actual matrix support.

\begin{proof}
Normalize the scalar weights and assume a counterexample with minimal $s$. If any limiting factor line reaches an added coordinate with nonzero read, the moving projection along that factor, together with discarding that corresponding added axis in the other two modes, eliminates a term and one scalar without changing the old block. This contradicts minimality. Thus all factor limits in the actual sequence are old. Normalize an invertible contraction in the square pair to the identity. By the first structural ingredient the limiting family is commuting.

Put $n=6+s$. Choose the denominator after passing to limiting projective coefficient lines of all $n+1$ terms, avoiding their finitely many annihilating hyperplanes and the determinant zero set. All coefficient-eigenvalue ratios are then bounded on bounded covectors. The exact enlarged commuting diagonalizable operators can be written
\[
 L_j(x)=\begin{pmatrix}
 M_j(x)&a_j(x)\\ b_j(x)^t&c_j(x)
 \end{pmatrix},\qquad
 M_j(x)\longrightarrow M_{\rm old}(x_{\rm old})\oplus\operatorname{diag}(x_{\rm new}).
\]
Here the extra row and column are the single surplus. This is the completion in Part II, S10--S12; it only requires the two full normalized matrix dimensions. The scalar corner is bounded by the trace identity. Gauge the off-diagonal factors so that $a_j$ stays bounded. If $\norm{a_j}\norm{b_j}\to0$, we may gauge both to zero. Otherwise write $\norm{a_j}=1$, $\norm{b_j}=B_j\ge c>0$ and take a subsequence. The upper-left exact commutation equation divided by $B_j$ and the commuting limit force the two limiting off-diagonal linear maps to be of the forms $u\ell(x),v\ell(x)$ for a common nonzero linear form $\ell$. At bounded $h_j\to h$ on moving hyperplanes $H_j\to H=\ker\ell$, the same exact commutator with a fixed nonzero pivot gives
\[
 b_j(h_j)=o(1),\qquad a_j(h_j)=o(1)/B_j.
\]
This is the single-surplus small-coupling argument, established in Part II, S10--S11. The following cluster consequence makes explicit the dimension accounting in its application here. For an isolated eigencluster of $M(h)$ of total multiplicity $d_0$, a Riesz contour avoiding the other eigenvalues and the corner has a projector $P_j$ in the full dilation of rank at most $d_0+1$, with $(P_j)_{11}\to Q$ (the spectral projector of $M(h)$) and $(P_j)_{21}\to0$. This follows by the Schur inverse formula on the contour and the characteristic-polynomial winding number; a corner in the cluster adds at most one root. Thus for every $x$ the top block of $L_j(x)P_j$ tends to $M(x)Q$ because $a_j(x)$ is bounded. Since the full commuting dilation is simultaneously diagonalizable, the selected block tensor is within border rank $d_0+1$. In particular its coefficient flattening rank cannot exceed $d_0+1$.

Over $\R$, a nonreal old joint character would make globally small product impossible, since the real spectrum of the full dilation and the small-coupling determinant imply that all eigenvalues on the small-coupling set are real. In the hyperplane case $H$ then cannot project onto the full old coefficient space, so $\ell$ vanishes on all pure-new covectors. Indeed otherwise one could adjust a new coordinate to meet $H$ with any prescribed old read. Take a pure-new $h$ with distinct nonzero new reads and the varying $h_j$ above. A separated new singleton cluster has at most two terms and its compressed aggregate tends to a new coordinate square; this contradicts the all-old limiting lines. Thus all old characters are real in the remaining case. Over $\C$ characters are already scalar.

Decompose the six-dimensional old commuting family into blocks for distinct joint scalar characters. On each block subtract its scalar character to obtain commuting nilpotents. For one block of size six there are the following exhaustive local possibilities; the full constructions in the cited sections are part of the accompanying proofs.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Maximal nilpotent type & Exact construction (Part IV)\\
\midrule
index 6, 5, or $J_4+1+1$ & Section 5 (regular or weighted-axis limits)\\
$J_4+J_2$ & Section 4 (cyclic six-point or Laurent chain)\\
$J_3+J_3$ & Section 3 (split and real nonsplit Gram)\\
$J_3+J_2+1$ & Section 8 (cyclic/cocyclic or one-middle)\\
$J_3+1+1+1$ & Section 9 (paired and unpaired directions)\\
\bottomrule
\end{tabular}
\end{center}
The common local bound is seven when the slice dimension is at most seven, as it must be by flattening the augmented limit. The proofs use the Hilbert $(1,3,2)$ algebra smoothing (Part IV, Section 6) and the exact one-middle hyperplane circuit (Section 7), including the rational finite verification of its two relation weights. These are bounds on matrix-space tensors, not assertions that every length-six commutative algebra acts regularly.

Here are the central constructions behind the table, including the real nonsplit case. They also explain why the local bound does not require complex evaluation points when the sole old character is real.

\paragraph{Two chains of length three.}
With three two-dimensional layers $P,M,Q$, a maximal nilpotent $A=J_3\oplus J_3$ has identity shifts between adjacent layers. The centralizer of $A$ consists of the $2$-square matrix polynomials in $A$. The identity $(A+tX)^3=0$ on the radical forces the constant matrix coefficient of $X$ to vanish. Thus $X$ has adjacent blocks $B_X,B_X$ and a free top-right block $C_X$. Commutation means exactly $[B_X,B_Y]=0$. This unital $2$-square family is diagonal, a limit of diagonal families with split characters, or in the real nonsplit case spanned by $I,J_2'$, where $J_2'=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$. Use low products $p_iq_i^t$, middle velocities $a_i,b_i$, and pole weights $\lambda_i,\mu_i^1,\mu_i^2$. The needed moment identities are
\begin{gather*}
 \sum_i\lambda_i p_iq_i^t=\sum_i\mu_i^j p_iq_i^t=0,\quad
 \sum_i\lambda_i a_iq_i^t=\sum_i\lambda_i p_i b_i^t=0,\\
 \sum_i\mu_i^j a_iq_i^t=\sum_i\mu_i^j p_i b_i^t=B_j,\qquad
 \sum_i\lambda_i a_i b_i^t=I_2 .
\end{gather*}
They suffice: in the seven terms
\[
 (p_i+t a_i+t^2 U_i)\otimes(q_i+t b_i+t^2 V_i)
 \otimes\big[t^{-2}\lambda_i c_0+
 t^{-1}(\mu_i^1c_1+\mu_i^2c_2)+h_i\big]
\]
all negative powers cancel. The free $U_i,V_i$ give the two mixed denominator banks, and $h_i$ give arbitrary low slices if the low products span $\mathrm{Mat}_2$.

In the diagonal case take the nodes $E_{11},E_{11},E_{22},E_{22},E_{12},E_{21},\mathbf1\mathbf1^t$. On each duplicate diagonal pair use as $\lambda_+,\lambda_-$ the roots of $z^2+z-1$, and middle velocities both equal to $\lambda_-e_r/(-1)$ and $-\lambda_+e_r/(-1)$, respectively. Let $\mu^r$ have weights $1,-1$ on pair $r$ and zero elsewhere. Use $\lambda=-1,-1,1$ on the last three nodes and velocities zero. The duplicate pair contributions have first moment zero, $\mu$ difference $e_r$ and weighted middle moment $\lambda_+\lambda_-/(-1)=1$. This proves the identities.

For the nonsplit case let $z_i=i$, $0\le i\le5$, and $w_i=1/\prod_{k\ne i}(z_i-z_k)$. Put $p_i=(1,-z_i)^t,q_i=(1,z_i)^t$, with a seventh low node $e_1e_2^t$ and zero pole weights on it. The first six weights are
\[
  \lambda_i=w_i(1+z_i^2),\quad \mu_i^1=w_i,\quad \mu_i^2=w_i z_i .
\]
The six $a_i$ rows are $(0,200),(60,60),(24,12),(6,2),(0,0),(0,0)$, with $b_i$ obtained by negating second coordinates and zero seventh velocities. Since $\sum w_i z_i^d=0$ for $d\le4$, the three pair relations vanish. Direct moment sums for the $a_i$ give $\sum w_i z_i^d a_i=e_1,e_2,-e_1,-e_2$ for $d=0,1,2,3$, respectively. Thus the two adjacent blocks are equal, with $B_j=I,J_2'$, and the last weighted Gram is $90I+190J_2'$. Applying its inverse to all low-left and middle-left vectors normalizes the Gram to $I$ without changing the common span of the two adjacent matrices. This finishes the nonsplit construction by the same Laurent limit.

\paragraph{A chain of length four with two middle positions.}
The noncyclic $J_4\oplus J_2$ case reduces to binary low factors, two middle-left vectors $k_1,k_2$ and two middle-right vectors $l_1,l_2$. The long shift and its square have blocks
\[
 p_0l_1^t+k_1l_2^t+k_2q_0^t,\qquad
 p_0l_2^t+k_1q_0^t ,
\]
where $p_0,q_0$ are the second low-coordinate vectors. All remaining nilpotent blocks are low-low. The same shape covers the noncyclic, unpaired $J_4\oplus1\oplus1$ case. Use seven distinct real $z_i$ with Lagrange weights $w_i$ (moments zero through degree five and one at degree six). Set
\begin{align*}
 P_i(t)&=(1,z_i)^t+t z_i^2 k_1+t^2 z_i^3 k_2+t^3U_i,\\
 Q_i(t)&=(1,z_i^2)^t+t z_i^3 l_2+t^2 z_i^4 l_1+t^3V_i,\\
 C_i(t)&=t^{-3}w_i c_0+t^{-2}w_i z_i c_1+t^{-1}w_i z_i^2 c_2+h_i .
\end{align*}
The moments kill every pole in $\sum P_i(t)\otimes Q_i(t)\otimes C_i(t)$. At $c_0$, the two middle identity terms both have moment degree six, as do the long shift's three blocks at $c_1$ and the square's two blocks at $c_2$. All their lower-degree counterparts vanish. Free $U_i,V_i,h_i$ fill the two mixed banks and low slices by the full low-factor and pair spans. This explicitly realizes both noncyclic shapes with seven terms.

In the cyclic $J_4\oplus J_2$ case the commuting regular representation reduces to the algebra
\[
 x^4=x^2y=0,\qquad y^2=\alpha x^2+\beta x^3+\gamma xy
\]
on $1,x,x^2,x^3,y,xy$. For $\alpha\ne0$ choose six distinct points on the three lines $X=0,X=a,Y=b$, two per line, satisfying
\[
 Y^2-\gamma XY-\alpha X^2+l_xX+l_yY+c-\beta t X^3=0 .
\]
At $t=0$ these can all be simple real points for real constants: take $a=1$, $l_y=0$, $c<0$, $l_x$ sufficiently negative and generic $b$ near a fixed bounded value. The two vertical discriminants and the horizontal quadratic discriminant are positive, with no line intersection among the chosen roots. Over $\C$ with complex coefficients choose generic constants for six simple complex points instead. The points continue for small $t$; their six basis evaluations are independent by restriction to the vertical lines followed by the horizontal line. At $(x,y)=(tX,tY)$ the line-product equation gives $x^2y$ with coefficients tending to zero, and the conic equation gives the desired $y^2$ rule up to terms tending to zero. Basis degrees at most three force every monomial of degree at least four to interpolate with coefficients tending to zero. This proves split smoothing; the $\alpha=0$ case follows by perturbation and cocyclic cases by transpose.

\paragraph{A local algebra with Hilbert vector $(1,3,2)$.}
For the length-six algebras occurring in the cyclic index-three cases the multiplication of three generators into a two-dimensional socle is given by independent symmetric forms $G,H$. Six evaluation points $v_i\in F^3$ suffice if their affine relation space has dimension two and the second moment map
\[
 (\lambda_i)\longmapsto\sum_i\lambda_i v_iv_i^t,\qquad
 \sum_i\lambda_i=0,\quad \sum_i\lambda_i v_i=0,
\]
is an isomorphism onto $\langle G,H\rangle$. Indeed two quadratic evaluations dual to this image complete an affine evaluation basis. Scaling the points by $t$ kills lower interpolation coefficients in products of generators and kills all higher products, giving the required regular multiplication tables.

After generic perturbation, use simultaneous diagonalization over $\C$ or over $\R$ in the split case. If the diagonal plane is $\sum n_j m_j=0$ with all $n_j\ne0$, take two nonzero distinct points on each axis with coordinate product $1/n_j$. Zero first moments determine their second moments from their weight sums $s_j$ by $m_j=-s_j/n_j$, exactly the indicated plane. For the nonsplit real case the moment plane is the graph of a nonzero linear functional on traceless symmetric binary matrices, mapping to the third coordinate square. Four planar points $(2,0),(1,1),(1,-1),(8/5,4/5)$ on the circle $x^2+y^2=2x$ have a two-dimensional zero-first-moment weight space. Its basis columns $(-1,1,1,0)$, $(-2/5,-4/5,0,1)$ give harmonic moment columns $(-2,0)$, $(4/25,12/25)$, so their second moment map is invertible and the weight sum is a nonzero functional. A planar rotation aligns this functional with the required graph, up to a nonzero real multiple. Take two nonzero distinct third-axis points with coordinate product that multiple. The affine relations then give exactly the required graph moment plane. This proves split real smoothing in this case too. All nongeneric pairs follow by closure.

The remaining partition reductions and their weighted-axis and one-middle constructions, including the cases with several cyclic or cocyclic singleton directions, are proved in full in Part IV, Sections 3--9. Every construction concerns the actual six-dimensional module, and the matrix entries and finite arithmetic witnesses are included there. In particular these local arguments have no hypothesis of a generic or smooth tensor in the old slice family.

For completeness the remaining square-zero case has a direct common construction. Let the nilpotent maps send a quotient of dimension $q$ to an image of dimension $p$, $p+q\le6$; put $m=6-p-q$. If one of $p,q$ is one, the square-zero coordinate-point smoothing and trivial scalar factors give bound six. Otherwise $p,q\ge2$ and the low pair slice span has dimension at most six. Perturb and enlarge that span to one spanned by seven products $p_i\otimes q_i$ with a relation $\sum_i\lambda_i p_i\otimes q_i=0$ having every $\lambda_i\ne0$ and both factor lists of full support. In the $2$-by-$2$ and $2$-by-$3$ cases this is an ordinary product circuit in the full space (use a binary or twisted Vandermonde evaluation). For $2$-by-$4$ the generic six-plane intersects a rational kernel pencil and its products span the plane; for $3$-by-$3$ the six-plane is cut by three bilinear normals with smooth determinant cubic, so its products span by cubic divisibility. The precise real and complex circuit proofs, including an explicit smooth cubic witness, are in Part III, Section 18, first constituent. Choose seven evaluations with every six independent. Let $\Lambda=\operatorname{diag}(\lambda)$. In the allowed spaces of middle velocities the weighted pairing between the orthogonal complement of the $q$ rows and that of the $p$ rows descends, modulo the opposite row spans, to a perfect pairing of dimension $7-p-q=m+1$. This follows from the displayed relation and nonsingularity of $\Lambda$. Pick $m$ dual rows $u_i,v_i$ with $\sum\lambda_i u_i q_i^t=\sum\lambda_i p_i v_i^t=0$, $\sum\lambda_i u_i v_i^t=I_m$. Then
\[
 \sum_{i=1}^7(p_i+t u_i+t^2U_i)\otimes(q_i+t v_i+t^2V_i)
       \otimes(t^{-2}\lambda_i c_0+h_i)
\]
has its negative powers cancel. Its finite terms supply the middle identity, arbitrary mixed identity banks by $U_i,V_i$, and arbitrary low slice span by $h_i$. Closure gives the seven-term bound. Polarization ensures that a local family all of whose nilpotents have index at most two is indeed square-zero.

If there are multiple character blocks, the small-block bounds stated above give a sum of at most seven except possibly a local size-five block whose slice dimension is seven, together with a distinct scalar singleton. By the five-dimensional algebra bound (Part I, section on two full modes at six; Part II, S13), this exceptional block has radical dimension six and square zero. Let $d(x)$ be its character and $e(x)$ that of the singleton, and $\eta_l(x)$ the independent new diagonal characters. If there is a small-coupling read separating $d$ from $e$ and all $\eta_l$, the size-five cluster has border rank at most six by the projector consequence, contrary to slice rank seven. In the globally small case such a read is generic. Otherwise $H$ lies in the finite union of the hyperplanes $d=e$ or $d=\eta_l$, so is one of them. If $H=\ker(d-e)$ it contains every pure-new read and singleton extraction contradicts all-old limits as above. If $H=\ker(d-\eta_l)$, choose a generic $h$ there separating $d$ from $e$ and the other new characters. Its cluster consists of the local five-block and precisely new $l$, a total multiplicity six, giving border rank at most seven but coefficient flattening rank eight. This final contradiction proves the theorem.
\end{proof}

The extra no-full $(3,1,1)$ limiting-span reduction in Part IV, Section 10 is also proved in the supplement. It does not remove the remaining singular and rectangular cases of budget seven, nor does the regular-square cancellation theorem itself imply positive-loss metric stabilization at budget seven.

\section{A uniform loss-gap threshold for any number of scalar axes}\label{uniformnew}
\begin{thm}[Two-full-nearest metric theorem]\label{twofullmet}
At budget six, suppose every old best border fit has at least two mode ranks equal to six (the mode positions may vary). For every fixed $s$ sufficiently large minimum weight $m=\min_l|w_l|$ suffices for exact metric stabilization. No upper ratio bound or restriction on the residual size is required.
\end{thm}
\begin{proof}
The full-mode case is supplied by Theorem~\ref{metric6full}. We give the paired extraction details needed in the deficient third mode; the algebra classification and exact rational matrices are in Part III, Sections 11, 14--15. Normalize new coordinates by factors $|w_l|^{-1/3}$ and pass to an old-best-fit limit $B$ using Theorem~\ref{cancel6}. For an offending ordinary sequence with outside error $h$, put $\varepsilon=h\,m^{-1/3}$. Compress the two full moving mode images to the limiting old six-supports and new axes. They are graphs over these subspaces, with new-to-exterior columns $O(\varepsilon)$, read using the matching new diagonal fibers. In the absence of a singleton selection, their limiting paired diagonal algebra has a square-zero old attachment with binary radicals. Its old projected slice plane extends to dimension at most six. The limiting space generated by the old parts of bounded paired actions on the limiting old slices has dimension five or six (the classification in Part III, Sections 11 and 14). If six, synthesize six old slices using the bounded paired actions and apply the full-mode orbit retraction (Part II, S52); the original slices are transferred by the bounded synthetic basis with new coefficients $O(\varepsilon)$. All old errors in this statement are $O(\varepsilon^2)$.

We spell out the five-generated-plane case, where such a six-slice basis is unavailable. Use five independent bounded action images of the actual old slices and keep \emph{all} physical old slices as redundant third outputs. Subtract fixed linear combinations of the synthetic five from the redundant slices so their limits are zero. All outputs belong to the moving pair plane, so the same exact paired algebra acts on them. The old/new paired operator blocks are $O(\varepsilon)$: compatibility reads the new-to-old blocks on the new diagonal fibers and the old-to-new blocks on the two concise old flattenings. Thus restricted old compatibility and paired commutators both have residual $O(\varepsilon^2)$.

After fixed old coordinate changes, the five synthetic limit slices form a tensor $B(G_0)$ with binary low spaces, high dimensions $4,4,3$, first two one-high banks identities, third bank a three-dimensional binary pair hyperplane $G_0$ and zero low-low-low block. The normal of the hyperplane has rank one or two, represented by the plane of matrices with last entry zero, or by symmetric matrices. Let $R_u=(R_{u,A},R_{u,B})$ lower high to low in the first two modes, for binary triples $u$: on a basis triple $(i,j,k)$ the maps send $A_{jk}$ to $a_i$ and $B_{ik}$ to $b_j$. The limiting radicals contain the six-dimensional subspace of these $u$ in the pair hyperplane times the binary third low space. Choose six bounded moving compatible operator pairs converging to this basis. A near-identity old gauge kills the low-low-low block and normalizes the first two one-high banks exactly; the third bank $G$ varies near $G_0$. Write the synthetic old tensor as
\[
 B(G)+D+J,
\]
where $D$ has exactly two high indices and $J$ three. For a pair $X=(X_A,X_B)$ write $F_C(X)=X_A\cdot C-X_B\cdot C$, and grade operators by high-degree change $-1,0,1$. The degree-zero kernel of the compatibility equations for the one-high tensor (operator grade $-1$) is exactly the eight $R_u$. The grade-$0$ operator kernel consists of scalar identity pairs and the grade-$1$ kernel is zero. These assertions follow from rank $63$ on $72$ variables in both canonical hyperplane cases, the displayed nine independent kernel directions, and continuity of a nonzero minor for varying $G$.

Accordingly for each of the six selected operators its grade-$-1$ part is $R_{v_a}+O(\varepsilon^2)$ with $v_a$ tending to the chosen basis $u_a$. The degree-one compatibility and grade-$-1$ commutation equations give
\begin{align*}
 F_{B(G)}(X_0^a)+F_D(R_{v_a})&=O(\varepsilon^2),\\
 [R_{v_a},X_0^b]+[X_0^a,R_{v_b}]&=O(\varepsilon^2).
\end{align*}
The joint linear map in $D$ and the six $X_0^a$ has rank $292$ on $320$ variables at either canonical case, and its correction-only submatrix rank $234$. These are the exact certificate ranks in Part III, Section 15. Its kernel of dimension $28$ consists of the $22$ low-to-high shear derivatives, namely $(L\cdot B(G),[L,R_{v_a}]_a)$, and six independent scalar corrections. These are actual tangent directions by differentiation of equivariance and commutation. Their independence persists for nearby $G,v_a$, hence both the kernel dimension and a nonzero singular-value lower bound persist, not just the rank at the fixed canonical point. Therefore $D$ differs from an actual shear displacement by $O(\varepsilon^2)$. Apply small genuine shears $I+L_i$ (each $L_i^2=0$) canceling this component, preserving lower grades. Then $D=O(\varepsilon^2)$.

In degree two the compatibility equation is now
\[
 F_{B(G)}(X_{+1}^a)+F_J(R_{v_a})=O(\varepsilon^2).
\]
Modding out by the grade-$+1$ image of $F_{B(G)}$, the map on $48$ triple-high coordinates has rank $48$ in both canonical cases. The rank persists because the image being quotiented out has constant rank. Hence $J=O(\varepsilon^2)$. The grade-one and grade-two equations also yield $X_0^a=\lambda_a I+O(\varepsilon^2)$ and $X_{+1}^a=O(\varepsilon^2)$ by the kernel statements. For each redundant physical old slice $M$ we consequently have
\[
 R_{v_a,A}M-MR_{v_a,B}^{t}=O(\varepsilon^2).
\]
Its double-high matrix has norm $O(\varepsilon^2)$ by rank $16$ on $16$ coordinates. Its one-high part lies within $O(\varepsilon^2)$ of the two canonical one-high low-third slices by rank $14$ on $16$ coordinates; the two kernel matrices persist exactly for varying $v_a,G$. The low-low part is arbitrary. All ranks just used are certified over the rationals in the included code, for both normals. In each application the conorm is bounded below locally by continuity and the explicitly persistent kernel.

Replace the five synthetic slices by $B(G)$ and each redundant slice by its indicated combination of two low-third slices plus its low-low part. This costs $O(\varepsilon^2)$. The resulting old tensor has border rank at most six: remove the two indicated slice combinations by a linear change of third coordinates and the remainder has only one-high and low blocks with binary low spaces, to which the six-point Laurent construction of Part I applies. Restore the fixed physical outputs and undo the bounded old changes and the first-two graphs. The graph contribution from new directions into the physical old block is $O(\varepsilon^2)$, since each mixed block is $O(\varepsilon)$ and each new-to-exterior graph column $O(\varepsilon)$. This proves the required old feasible approximation within $O(\varepsilon^2)$, including the residual physical slices not in the synthetic five. The constants are along the limiting sequence for fixed $s$.

Singleton selection gives the relative deletion margin of the quantitative proof; alternatively the paired extraction just stated yields squared loss at least $d^2+h^2-O(h^2m^{-2/3})>d^2$ for $h>0$. At $h=0$ exact cancellation settles feasibility. Border competitors may be approximated by ordinary ones with array discrepancy $o(h^2)$, so the margin also excludes nonembedded border minimizers. Ordinary substitution when $h=0$ gives the complete ordinary optimizer equality. The proof only uses the minimum magnitude for this fixed-$s$ rescaling.
\end{proof}

Let $\mathcal U$ be the closed set of Tucker-feasible old tensors with at most one mode rank six; equivalently at least two ranks are at most five. Define
\[
 g(T)=\operatorname{dist}(T,\mathcal U)^2-d^2,\qquad R=\max(1,\norm T).
\]
\begin{thm}[Uniform polynomial sufficient threshold]\label{uniformgap}
At budget six, if $g(T)>0$, absolute effective constants $C,N$ exist such that exact metric stabilization holds for \emph{every} finite number of disjoint scalars, of arbitrary weights satisfying
\begin{equation}\label{eq:uniform}
 \boxed{\displaystyle \min_l |w_l|\ \ge C R\,\max(1,R^2/g(T))^N .}
\end{equation}
The constants can be chosen for both fields, independently of old ambient dimensions, $s$ and all ratios of the weights. This is a polynomial numerical gap bound, not a uniform polynomial bit-complexity assertion in an unspecified lower bound on the gap.
\end{thm}
\begin{proof}
We give the dimension-independent deletion and compression argument. Degrees and constants need not be optimized. Normalize $\norm T\le1$ using $R$ and take positive weights by phase or sign changes in one new mode. Then $0<g\le1$. If a Tucker-feasible tensor $B$ has loss at most $d^2+g/2$, two mode sixth singular values cannot both be below $\gamma=g/32$: discard their last singular directions by commuting orthogonal projections, moving by at most $2\gamma$ and increasing squared loss by less than $g/2$. This would reach $\mathcal U$, a contradiction. Thus there is a two-strong Tucker window of margin $g/2$ and singular bound $\gamma$.

\paragraph{Dimension-independent near-diagonal algebra.}
Consider an ordinary augmented competitor with squared loss at most $d^2+\delta$, $\delta\to0$, old block $C_*$, outside error norm $h$ and minimum weight $m$. All old blocks and residual norms are uniformly bounded by an absolute $L$. In each flattening take the new rows and new-new matching columns. Their matrix is $\operatorname{diag}(w_l)+E$, $\norm E\le h$, and the Schur complement gives a rank-six approximation to the old flattening within $h^2/(m-h)$. Project onto the three leading old mode spaces to get a Tucker-feasible $B_*$ with $\norm{C_*-B_*}\le3h^2/(m-h)$. For large $m$ this is within the Tucker window. Choose two strong modes of $B_*$, denote them first and second, of old support dimension six. In rescaled axes $w_l^{-1/3}$ the actual tensor $Y'$ differs from $B_*\oplus D_s$ by $O_L(\varepsilon)$, where $\varepsilon=h m^{-1/3}$. Its first two mode ranks are exactly $n=6+s$ by the singular gap $\min(1,\gamma)/2$. Their mode images are graphs over the selected old supports plus the $s$ new lines, of graph Frobenius norm $O_L(\varepsilon/\min(1,\gamma))$. Compress these two modes; the resulting square-pair actual list has two independent factor bases.

The compatible paired diagonal algebra of that list has dimension $n$, acting diagonally with the same diagonal reads on the two factor bases. Let $\mathcal E$ consist of arbitrary paired old $6$-square matrices, common new diagonal scalars, and zero mixed and off-diagonal new blocks. The compatibility equation on $B_*\oplus D_s+O_L(\varepsilon)$ implies that for any pair $X$ in the actual algebra,
\[
 \norm{X-P_{\mathcal E}X}_F\le C_L\varepsilon\min(1,\gamma)^{-1}\norm X_F .
\]
Indeed each old-new matrix block is read either on an anchor fiber directly or on an old flattening with inverse singular gap; their Frobenius squares sum over disjoint output blocks. Off-diagonal new entries and the mismatch of matching new diagonal reads are read directly on new anchor fibers. No bound involving $\sqrt{s}$ or the weighted diagonal norm is used. Projection is injective, inverse norm at most two for small $\varepsilon/\gamma$, and its image $\mathcal A'\subset\mathcal E$ has codimension $q=2(6)^2-6=66$.

For the orthonormal pairs $J_l=(E_{ll},E_{ll})/\sqrt2$, $\sum_l\operatorname{dist}(J_l,\mathcal A')^2\le q$. Whenever $s\ge529$ some projection $v=P_{\mathcal A'}J_l$ has $\alpha=\norm v^2\ge7/8$. Then $\sqrt2v$ has matching diagonal entry $\alpha$ at $l$, and the remaining paired Frobenius norm $\sqrt{2\alpha(1-\alpha)}\le1/2$. Its old blocks and other new entries therefore have operator norm at most $1/2$. On the fixed contour $|\zeta-1|=1/4$ the resolvents of these diagonal-block operators are uniformly bounded, with spectral projectors exactly $E_{ll}$. Lift $\sqrt2v$ to the actual compatible algebra at error $O_L(\varepsilon/\gamma)$. Resolvent perturbation produces matching rank-one projectors $E_{ll}+O_L(\varepsilon/\gamma)$ in the two actual factor bases, selecting a single actual product term. Rank two of the projector difference bounds its Frobenius norm as well. Applying the selector to the tensor and lifting the graphs gives a rescaled selected term $\lambda(e_l+u)\otimes(e_l+v')\otimes(e_l+w)$ with $\lambda$ bounded away from zero, close to one, and maximum off-axis vector norm $q_0=O_L(\varepsilon/\gamma)$. In this estimate the Frobenius action on $D_s$ is its projector difference's norm, not $\norm{D_s}$.

\paragraph{A local relative error estimate, including unequal weights.}
Let $h_l$ be the norm of the current physical error on entries touching axis $l$, put $W=|w_l|$ and $b_l=h_l W^{-1/3}$. Its rescaled local norm is at most $b_l$. Remove the selected term temporarily. On the complement of $l$ the remainder has, in the first two modes, $n-1$ singular values bounded below, by comparison to $B_*\oplus D_{s-1}$ and the initial small spill $O(q_0^3)$. Its ranks are at most $n-1$, hence equal. Consequently its scalar graph reads on the $l$ rows from their complement have operator norm $O((b_l+q_0^2)/\gamma)$. The two-$l$ fibers, using one graph read for the first and second missing vector and both reads for the third, now give
\[
 q_0\le C_L[b_l+\gamma^{-2}(b_l+q_0^2)^2].
\]
For the two-read contraction on $D_{s-1}$ use the Euclidean norm bound on coordinatewise products; it is independent of $s$. Initial closeness gives absorption of the fourth-power term when $m$ exceeds a fixed power of $\gamma^{-1}$, and hence $q_0=O_\gamma(b_l)$ and graph read norms $O_\gamma(b_l)$. This is also valid at $h_l=0$, forcing zero deviations.

Restoration must not depend on the other weights. Write the physical selected product as
$\lambda(W^{1/3}e_l+a)\otimes(W^{1/3}e_l+b)\otimes(W^{1/3}e_l+c)$.
The physical graph reads $f_A,f_B$ of the remainder equal $W^{1/3}$ times the corresponding normalized reads composed with inverse restoration on the complementary coordinates. Thus $\norm{f_A},\norm{f_B}=O_\gamma(h_l)$ and $|f_A(a)|,|f_B(b)|=O_\gamma(h_l^2 W^{-1/3})$. Writing $E$ for the current physical signed error, the graph identity on the two-$l$ fiber yields exactly
\[
 \lambda[W^{2/3}-W^{1/3}f_B(b)]a
   =E_{*,l,l}-f_B(E_{*,*,l}),
\]
with asterisks indicating complementary indices. This bounds $\norm a$ by $O_\gamma(h_lW^{-2/3})$ and similarly $\norm b$. For $c$, put $F=f_A\otimes f_B$:
\[
 \lambda[W^{2/3}-f_A(a)f_B(b)]c=
 E_{l,l,*}-F(T_{\rm old}+E_{*,*,*})-F(D_{\rm rem}).
\]
To bound the apparently unbounded last term, on every other new fiber $(l,j,j)$ use the first graph identity
\[
 w_j f_A(e_j)=E_{l,j,j}-f_A(E_{*,j,j})
     -\lambda[W^{1/3}-f_A(a)]b_j c_j .
\]
Multiply by $f_B(e_j)$ and take Euclidean norm over $j$. The two error contributions are $O_\gamma(h_l^2)$; the last is $O_\gamma(h_l^2\norm c)$ because $b_j f_B(e_j)=W^{1/3}v'_j g_B(e_j)$ in normalized graph coordinates and $v',g_B=O_\gamma(b_l)$. Absorb this into the previous left side for large $m$. Therefore all three physical complementary vectors are $O_\gamma(h_l W^{-2/3})$, and the spill away from $l$ is $O_\gamma(h_l^3/W^2)$.

Delete the term and the three $l$ axes. The resulting ordinary array is feasible at the decreased rank and scalar count, and its squared loss decreases by at least $h_l^2/2$ for sufficiently large $m$. Its outside error updates as
\[
 h_{\rm next}^2=h^2-h_l^2+O_\gamma(h_l^3/m^2).
\]
All constants used are controlled by fixed powers of $\gamma^{-1}$ and the absolute loss bound: the graph inverses, projection inverse, fixed-contour resolvent, and the absorption inequalities above. The Schur window needs only a fixed inverse power of $g$. Thus a fixed power of $g^{-1}$ suffices to repeat deletion until fewer than $529$ axes remain. This is a finite reduction with no weight ratio in its estimates.

\paragraph{Absolute bound on the terminal problem.}
For fewer than $529$ residual axes, compress each old mode to the span of the old projection of the offending array's support and one old nearest border fit. Each dimension is at most $12+529$. The old distance squared and that array's augmented squared loss decrease by the same discarded target norm squared. The Tucker-bad gap cannot decrease: the old feasible minimizing fit is retained, and every Tucker-bad array in the compressed space belongs to the original Tucker-bad set. Padding by zeros preserves these distances and the gap, by orthogonal projection. Thus we reduce to one fixed old format and finitely many residual axis counts, independently of the original format.

For targets in that fixed format with norm at most one and gap at least $\eta>0$, Theorem~\ref{twofullmet} holds uniformly, also for unequal minimum weights: otherwise take a convergent sequence of targets in that compact set, whose limiting nearest fits have two full modes, and apply its relative extraction proof. The constants along a subsequential limit are enough. The bad fit sets, distances and exact optimizer inclusion are semialgebraic over the rational field; ordinary rank is a polynomial image and border rank its Euclidean closure. Quantifier elimination therefore gives a finite semialgebraic function
\[
 H(\eta)=1+\sup\{m:\mathcal B(\eta,m)\},
\]
where $\mathcal B(\eta,m)$ says that one of these terminal targets admits an offending array, with all remaining weights of magnitude at least $m$.
Use zero for the empty supremum. One-variable semialgebraic growth bounds $H(\eta)$ by an effective fixed $C\eta^{-N}$ for $0<\eta\le1$. The exponent and constants depend only on this fixed-format formula (and the field, taking the larger choice). This is the compact threshold argument of Part III, Section 17 applied with the at-most-one-full Tucker-bad set; all exact hypotheses here are ensured by the positive gap. Combine with the explicit deletion-stage fixed-power bound.

For exact optimizer equality at finite weights, not just asymptotic strict comparison, suppose a nonembedded augmented border offender had outside error $h>0$ and loss at most $d^2$. Approximate by ordinary arrays of loss at most $d^2+\delta_j$, $\delta_j\to0$. Perform the deletion procedure on each, using the same fixed weights. The terminal value bound forces the total sum of local $h_l^2$ over removed axes to be at most $2\delta_j$. Telescoping gives terminal outside error tending to $h>0$, since $\sum h_l^3\le L\sum h_l^2$. Along a subsequence the retained axis subset is fixed, and the terminal arrays converge subsequentially by the loss bound. Their limit contradicts terminal complete optimizer equality. If no axes remain, the outside error is already zero, likewise impossible. At $h=0$ use universal cancellation and ordinary scalar substitution. Rescale by $R$ to obtain \eqref{eq:uniform}. This proves the exact threshold for both optimizer conventions.
\end{proof}

The positive gap condition is stronger than merely requiring every border-nearest fit to have two full modes: it is a condition on the entire Tucker loss window. We do not assert that the gap is always positive. The detailed weighted identities and the explicit absolute terminal count also appear in Part IV, Section 1.

\section{One full nearest mode: finite schemes and a positive-dimensional sector}\label{onefullnew}
We use complex scheme intersections even for real data. For an old best fit $B$ of mode rank six in the third mode, its opposite matrix slice plane $W\subset A\otimes B_2$ has dimension six. Write
\[
 X=\mathbb P(W)\cap\operatorname{Seg}(\mathbb P A\times\mathbb P B_2)
\]
for the scheme of its rank-one lines. Call the low-support finiteness condition the assertion that for every $A'\subset A$ and $B'\subset B_2$ with $\dim A'+\dim B'\le6$, the analogous intersection with $\operatorname{Seg}(\mathbb P A'\times\mathbb P B')$ is empty or zero dimensional.

\begin{thm}\label{finitefull}
At budget six, suppose every old nearest border fit has a full mode with opposite pair plane satisfying low-support finiteness. Then exact metric stabilization holds for every fixed $s$ and sufficiently large minimum weight of arbitrary unequal scalar summands, over either field. In particular finite rank-one intersection $X$ suffices, with no bound on its scheme length, no reducedness assumption, and no assertion that $X$ spans $W$.
\end{thm}

The following proof includes the length-free step; the preliminary finite, possibly nonreduced, length-six case and the low-support extension are also in Part IV, Sections 11--13.

\begin{proof}
For a sequence of potentially offending competitors with minimum weight tending to infinity, normalize new axes by the cube roots of their magnitudes, denote the outside error by $h$ and normalized error bound by $\varepsilon=h\,m^{-1/3}$, and pass to an old nearest limit using cancellation. As in the previous proofs the $h=0$ case is settled by cancellation/substitution, and border arrays can be approximated by ordinary lists with discrepancy $o(h^2)$. We prove extraction along any ordinary sequence with a nearest limit satisfying the criterion.

The third flattening rank of the normalized arrays is eventually $6+s$ by the limiting singular gap. Thus the $n=6+s$ pair products of their first two factors are independent and their pair planes $W_j$ converge to $W^+=W\oplus\langle e_l f_l\rangle$. The projective Segre intersection of this limit consists of the old scheme $X$ and $s$ additional isolated reduced points $[e_l f_l]$. To see the scheme assertion, in an old affine factor chart with a nonzero old coordinate of each factor the old-new mixed zero entries force all new factor coordinates to vanish; in a chart at an added point the zero mixed entries likewise fix both factors to their added lines, including infinitesimally. At most one moving pair can approach each new simple point (or use the local inverse function theorem). After subsequences the old-like moving subset has length $t\ge6$, with a flat Hilbert limit $Z\subset X$ as a length-$t$ scheme, even if $X$ itself has curves. The inclusion follows from the moving plane incidences, by properness of the point Hilbert scheme. All new factor coordinates vanish on $Z$ scheme-theoretically.

\paragraph{An annihilating pairing and a degree bound.}
Choose affine linear gauges nonzero on all points of the old support. Write $R_0$ for the coordinate algebra of the finite scheme $Z$, of dimension $t$, and $A_0,B_0\subset R_0$ for the respective linear coordinate subspaces containing $1$. Put $H=\operatorname{span}(A_0B_0)$. For any nonzero functional $\psi$ annihilating $H$, the bilinear pairing $P(u,v)=\psi(uv)$ has radical an ideal $I$, and its quotient $R_0/I$ has a nondegenerate pairing of rank $r$. The projected coordinate dimensions $a',b'$ satisfy $a'+b'\le r$ by orthogonality. The quotient is the coordinate ring of a length-$r$ closed subscheme of $Z$ with factor supports $a',b'$.

Whenever $a'+b'\le6$, low-support finiteness implies that the linear span of this subscheme cuts its smaller Segre in a finite scheme. A generic complementary linear section through this span has a proper intersection: choose general hyperplanes through the fixed span successively, cutting the positive-dimensional components outside its finite base locus. The length is at most the Segre degree, so
\[
 r\le \binom{a'+b'-2}{a'-1}.
\]
Here the degree is the coefficient of $h_1^{a'-1}h_2^{b'-1}$ in $(h_1+h_2)^{a'+b'-2}$; proper linear sections have this length since the Segre is Cohen--Macaulay. If one factor dimension is one the bound is one. The bound and $a'+b'\le r$ exclude $r\le5$ (a nonzero annihilator cannot have $r=1$ since $1$ belongs to $H$). For $r=6$ the only pair is $(3,3)$, and for $r\ge7$ necessarily $a'+b'\ge7$. Write $a_0=\dim A_0$, $b_0=\dim B_0$. If $t>6$ and $r=6$, both $a_0,b_0\le3$ would make the whole length-$t$ scheme lie in a finite $3$-by-$3$ section of degree six. Hence one dimension is at least four. Choosing orientation by transpose when necessary gives, for every such $\psi$,
\begin{equation}\label{eq:residualdim}
 q=t-a'-b_0\ge0,\qquad
 q\le t-7\ (t>6),\quad q=0\ (t=6).
\end{equation}

\paragraph{Residual-rank transfer.}
Let $U_j$ be the $t$-plane spanned by the old-like products. Their reduced coordinate algebras can be trivialized to the limit algebra $R_0$ with convergent multiplication and coordinate reads: choose affine monomials forming a basis at the flat limit; they remain a basis in a neighborhood by finite flatness. All new coordinate functions tend to zero in this trivialization. Every unit matrix $P_j\in U_j$ is the evaluation on coordinate products of a unique functional $\phi_j$ (the actual old-like products are independent). If $\phi_j$ bounded, new-new components tend to zero. Otherwise normalize $\psi_j=\phi_j/\norm{\phi_j}\to\psi$ with unit norm; its evaluated matrix $M_j=P_j/\norm{\phi_j}\to0$ implies $\psi(H)=0$.

Split the limit algebra as $R_0=B_0\oplus E\oplus F_0$ with $\dim E=a'$, $\dim F_0=q$, and $B_0+F_0$ the annihilator of $A_0$ under the pairing $P$. Choose old-coordinate combinations $a_i$ and fixed $E$ basis $e_i$ giving an invertible pairing matrix $P(a_i,e_j)$. With a moving old basis $b_j(m)$ tending to a basis of $B_0$, every new second-factor coordinate $u_m\to0$ decomposes as
\[
 u_m=\sum\gamma_i b_i(m)+\sum\delta_i e_i+\sum\theta_i f_i,
 \qquad \gamma,\delta,\theta\to0 .
\]
Pairing against the selected old $a_i$ using $\psi_m$ gives exact linear equations whose observed old-coordinate products are entries of $M_m$ and hence $O(\norm{M_m})$. Thus $\delta=\delta_0+L_m\theta$, with $\delta_0=O(\norm{M_m})$ and a bounded matrix $L_m$ independent of the new coordinate. Absorb it into shifted $F_0$ basis vectors. Pair each new first-coordinate $v_m\to0$ against $u_m$. The old basis terms are $o(\norm{M_m})$ by the exact old-coordinate product reads, and the $E$ terms with $\delta_0$ likewise because $v_m\to0$. The remaining part, as a matrix across all new rows and columns, factors through the $q$ shifted vectors. Therefore, after rescaling to the unit original matrix, every limiting new-new block has rank at most $q$.

For a Grassmann limit $U\subset W^+$ of $U_j$, the projection to the new diagonal matrices has dimension at least $t-6$. A linear space of diagonal matrices has an element of rank at least its dimension: choose coefficients avoiding the finitely many nonzero coordinate hyperplanes. The bound \eqref{eq:residualdim} applies to each unit vector limit (orientation may depend on its normalized functional but rank is invariant). If $t>6$ it is incompatible with that diagonal projection dimension. Hence $t=6$, and the same estimate makes $U=W$. This proves one term approaches each added square and the old group remains uniformly transverse to the normalized new product matrices, regardless of old scheme spanning or coefficient conditioning.

\paragraph{Extraction and metric conclusion.}
Every unit matrix in $W_j$ has mixed old/new blocks $O(\varepsilon)$, by the full third flattening's bounded singular inverse and the outside error. At one of the $s$ new pairs, normalized first/second factors consequently have old norms $O(\varepsilon)$. The corresponding third coefficient vector is bounded by the uniformly transverse selector onto that pair annihilating the old-group span and other new pairs, applied to the normalized tensor (fixed $s$). Its all-old spill is $O(\varepsilon^2)$. Remove these $s$ terms and project to old axes: an ordinary length-six tensor differs from the old block by $O(h^2m^{-2/3})$. For bounded old blocks this gives a squared loss at least $d^2+h^2-O(h^2m^{-2/3})$, excluding improved or nonembedded optimizers when $m$ large. This is the required extraction, including all unequal weight ratios. Ordinary substitution and cancellation settle $h=0$ and the converse embeddings.
\end{proof}

\paragraph{A genuinely positive-dimensional instance.}
The six-plane of $3$-by-$4$ Hankel matrices $(x_{i+j})$ has rank-one locus the rational normal quintic $(1,t,t^2)\otimes(1,t,t^2,t^3)$ including infinity. If $x_0\ne0$, the rank-one equations force the geometric progression; otherwise a first nonzero $x_j$ with $1\le j\le4$ gives a two-square minor $-x_j^2$, leaving only infinity. The irreducible curve spans factor dimensions $3$ and $4$, so a support pair of sum at most six cannot contain it and cuts it in a finite scheme. Thus the condition genuinely permits positive-dimensional intersections with deficient opposite modes. Any six distinct real parameters span the Hankel space and give a tensor of border rank six. This illustrates the plane criterion, not a separate claim that this particular tensor must be a nearest fit at positive loss.

\section{Exact metric stabilization for an all-deficient rank-five-support class}\label{koszulnew}
\begin{thm}
At budget six, suppose every old nearest border fit either meets a metric hypothesis already proved here, or admits an ordinary six-term representation in which each of the three factor matrices has mode support dimension five and Kruskal column rank five. Then exact stabilization holds for every fixed $s$ and sufficiently large minimum of arbitrary unequal weights, over both fields. This additional criterion has no full old mode.
\end{thm}
Here Kruskal rank is the largest $q$ such that every $q$ columns are independent \cite{kruskal}; we use its rank-five condition, not a claim that Kruskal's uniqueness theorem itself gives metric stabilization.

\begin{proof}
We prove a relative extraction in the new class, retaining physical ambient coordinates outside the indicated supports. By independent invertible basis changes on the three supports, the six factor lines in each mode normalize to the five coordinate lines and $u=(1,1,1,1,1)^t$ with matched order. Here Kruskal rank five means every five columns independent, so the coordinates of the sixth in the first five bases are nonzero. The changes need not be unitary; fixed norm equivalence along a limiting sequence suffices. Let $V$ be the five-dimensional third support. Use the first Koszul flattening
\[
 F(a\otimes b\otimes c): A^*\otimes V\longrightarrow B_2\otimes\Lambda^2 V,
 \qquad (\alpha,z)\longmapsto\alpha(a)b\otimes(c\wedge z).
\]
Each nonzero term contributes rank four. The six image subspaces for the limiting nearest fit are $e_i\otimes(e_i\wedge V)$, $1\le i\le5$, and $u\otimes(u\wedge V)$. They form a direct sum: the intersection of the first five spaces with the last would give a common wedge in every $e_i\wedge V$, hence zero. The same statement for row spaces follows because a common row covector would annihilate all five $e_i$. Thus $F(B)$ has rank twenty-four, independently of all nonzero term weights, and its image is the displayed sum $I$. The swapped first-second Koszul map has the same property.

\paragraph{Exact simple incidence.}
Candidate projective pairs $(b,c)$ with $b\otimes(c\wedge V)\subset I$ form a closed scheme (the conditions are linear on bilinear coordinates). For every $z$ there must be $s(z)\in u\wedge V$ such that
\[
 b_i(c\wedge z)-s(z)\in e_i\wedge V\quad(1\le i\le5).
\]
Compare rows $i,l$ on a wedge coordinate $(j,k)$ disjoint from $\{i,l\}$. If $b_i\ne b_l$, $c$ is supported inside $\{i,l\}$, since
$(b_i-b_l)(c_j z_k-c_k z_j)=0$ for all $z$. For nonconstant $b$, the intersection of all unequal-pair sets can be nonempty only if one index $i$ is exceptional and the other four $b$ entries equal. Then $c=e_i$ projectively. Comparing the other rows gives $s(z)=b_{\rm common} e_i\wedge z$, and its required inclusion in $u\wedge V$ for every $z$ forces $b_{\rm common}=0$. Thus $(b,c)=(e_i,e_i)$. If $b$ constant, the same comparison forces $c=u$. These six points exhaust the incidence also over $\C$. They are simple: at a singleton, differentiating unequal-row equations forces $\dot c$ radial, comparing the four remaining rows forces their $\dot b$ entries equal, and their common derivative must vanish by the $u\wedge V$ condition. At $(u,u)$ every row comparison forces the derivatives of all $b$ entries equal, then $\dot c$ radial by the same wedge-space inclusion. These are zero projective tangent spaces. The arguments are linear consequences of the incidence, which can be expressed by a fixed linear splitting for $s$, so simplicity is scheme-theoretic.

\paragraph{Select actual terms after augmentation.}
Consider a potentially offending sequence at unbounded minimum weights, rescale the new axes and use cancellation to obtain a nearest limit of the indicated class. Write the rescaled outside error bound $\varepsilon=h m^{-1/3}$. Fix a third-mode linear projection $P$ to $V$, identity on the old support, sending each new third basis vector to a distinct projective line $t_l\in V$ different from the six old lines. Keep all first/second ambient coordinates. In the projected arrays the two Koszul maps tend to the direct sum of old rank twenty-four and $s$ rank-four blocks, one for each new axis. An ordinary length-$n$ list, $n=6+s$, has each term contributing at most four, so both actual ranks exactly $4n$ for large sequence index, and each term image decomposition is direct.

The limiting first Koszul image is
\[
 I^+=I\oplus\bigoplus_l e_l^{\rm new}\otimes(t_l\wedge V).
\]
Its candidate pair points consist precisely of the six old ones and $(e_l^{\rm new},t_l)$, one per new axis. A nonzero new row forces $c$ parallel to $t_l$, no other new row possible, nor any old row by the preceding incidence. Old ambient exterior rows outside the support must vanish. Linearizing at old points forces every new row variation to vanish because the old $c$ differs from each $t_l$; at a new point forces all other new and old rows zero by the candidate exclusion, and the remaining variation in $c$ radial. Thus all these points are simple. In a moving Grassmann chart, choose an invertible square minor of the differential of the incidence equations at each simple point. The inverse function theorem gives at most one nearby candidate point for any sufficiently close plane. Compactness excludes other limits. All $n$ actual terms have distinct candidate pairs (their image spaces are independent), and hence one occurs at each point. Apply the same argument to the swapped Koszul image, matching by projected third-factor lines, all distinct at the limit. The normalized $AB$ product pairs of actual terms then tend to the five matching diagonals, $u\otimes u$, and the new diagonal pairs; these $n$ products are independent. The corresponding full third-factor coefficient vectors, not just their projections by $P$, are uniformly bounded by the inverse of this uniformly transverse product list applied to the original rescaled array.

\paragraph{Relative error without a full-mode flattening.}
Let the old block vary toward the limiting nearest fit at an unspecified rate. In the projected Koszul matrix the old/new cross blocks are $O(\varepsilon)$, the new diagonal block is within $O(\varepsilon)$ of the rank-$4s$ target block, and the old block tends to the rank-twenty-four matrix. Truncate the old block to rank twenty-four. By Weyl's inequality its remaining singular values are $O(\varepsilon)$, since the entire matrix of rank $4n$ is within $O(\varepsilon)$ of the block-diagonal matrix with the actual old block and target new block, and the corresponding leading singular gaps are intact. The actual image is therefore within Grassmann distance $O(\varepsilon)$ of the direct sum of this moving rank-twenty-four old image and the fixed anchor image blocks; the old component tends to $I$ without any assumed rate.

For a selected new term whose projected $c$ tends to $t_l$, the old row vector $b_{\rm old}$ must satisfy
\[
 \operatorname{dist}\bigl(b_{\rm old}\otimes(c\wedge z),I_{{\rm old},j}\bigr)
     =O(\varepsilon)\norm z
\]
for unit normalized projected $c$ and $b$. The map taking an old vector to the family of these quotient reads has a positive least singular value at the limit, because there is no old incidence point with $c=t_l$. Hence $\norm{b_{\rm old}}=O(\varepsilon)$. The swapped incidence similarly bounds $\norm{a_{\rm old}}$. The full third coefficient vector is bounded by the matched product-basis argument above, so the all-old spill from each selected new term is $O(\varepsilon^2)$. Removing the $s$ new terms and projecting the remainder to old axes gives an ordinary rank-six array within $O(h^2m^{-2/3})$ of the old block. With fixed $s$ the relative squared-loss argument is identical to Theorem~\ref{finitefull}; border lists are approximated to $o(h^2)$, and $h=0$ is covered by exact cancellation and ordinary substitution. This proves stabilization in the indicated all-deficient class.
\end{proof}

The proof uses the first Koszul rank and a simple incidence scheme, not the existence of three full flattenings. It does not assert every all-deficient best fit is in this ordinary Kruskal class. Part IV, final section supplies the same incidence and rank certificate in detail; other deficient classes are not presumed.

\section{Separated families of near-optimal decompositions}
\begin{thm}\label{failure}
There is a rational symmetric $14$-cube $B$ with real and complex border ranks and all mode ranks fourteen. Over either field, fix $s=1$ and any $M>0$. For every sufficiently small positive squared-loss bound the ordinary rank-fifteen sublevel about $j_M(B)$ admits no deformation retraction onto its embedded ordinary sublevel.
\end{thm}
\begin{proof}
Use indices in $\mathbb Z/15$. Let $I=\{1,2,4,8\}$ and $J$ the remaining ten nonzero residues. The negatives of the ten unordered sums from $I$ (repetitions allowed) give $J$ bijectively. Define $B$ by ones on permutations of $(i,j,-i-j)$ for $i,j\in I$ and zeros elsewhere on the nonzero indices. Every slice is nonzero and distinct slices have disjoint supports. In particular all mode ranks are fourteen.

To prove the upper bound let $\omega=\exp(2\pi\mathrm i/7)$ and use fourteen vectors in the ordered low coordinates $I$,
\[
 p_{u,j}=(1,u\omega^j,u\omega^{2j},\omega^{3j}),\qquad
 \alpha_{u,j}=(-1)^u\omega^{-j}/u,\qquad u=1,2,\quad 0\le j<7.
\]
Then $\sum\alpha p^{\otimes3}=0$: Fourier summation selects exponent sums 1 and 8, and the corresponding monomials each have coefficient $u$, canceled by the two signs. The squares span the ten-dimensional symmetric square. Indeed the pair sums of $0,1,2,3$ run from 0 to 6; the repetitions at 2,3,4 have distinct powers of $u$ in their two coefficients. Fourier inversion followed by evaluation at $u=1,2$ separates all ten monomials.

The certificate works over $\R$ as well. For $\xi_j=\exp(\pi\mathrm i j/7)$ replace $p$ by $\xi_j^{-3}p$ and $\alpha$ by $\xi_j^9\alpha=(-1)^{u+j}/u$. The entries now come in reverse conjugate pairs. Apply the same invertible complex linear transformation taking each such pair to its real and imaginary parts. This produces real vectors, preserves cancellation and gives real spanning by the rank of the resulting real matrix.

In either field choose high vectors $h_{u,j}$ solving
$\sum\alpha p^{\otimes2}\otimes h=B_{IIJ}$ by spanning. Then
$t^{-1}\sum\alpha(p+t h)^{\otimes3}\to B$.
This gives embedded ordinary fits of length fifteen arbitrarily close to $j_M(B)$ by adjoining the new product.

\paragraph{A different approach to the same tensor.}
Take the fifteen nonzero Boolean vectors $p$ of length four, weighted by $\alpha_p=(-1)^{|p|+1}$ with $|p|$ their Hamming weight. Inclusion-exclusion gives $\sum\alpha=1$ and $\sum\alpha p^{\otimes j}=0$ for $1\le j\le3$, since each monomial misses a variable. Their squares span by singletons and pairs. Again choose $h_p$ solving the same mixed-block equation. For the new axis $e$ we obtain
\[
 t^{-3}\sum_p\alpha_p(p+t M^{1/3}e+t^3h_p)^{\otimes3}
 \longrightarrow j_M(B).
\]
All fifteen factor lines tend into the old space.

\paragraph{The separating invariant.}
In a small neighborhood of the center all three mode ranks stay fifteen. For ordinary length fifteen the factor matrices are invertible, so the terms are unique up to permutation and vary locally continuously: choose contractions with nonzero denominators and pairwise distinct ratios in the third factor basis, then use the simple spectral projections as in Theorem~\ref{general}. Every product pair belongs to the corresponding slice space. At the center these spaces have no mixed old/new entries, so a limiting triple has all lines old or all on the new axis. By compactness, throughout a sufficiently small neighborhood each term has its lines in one of two disjoint neighborhoods of these alternatives. The number near the new axis is locally constant. It is zero on the Boolean family and one on embedded fits by uniqueness. A deformation in a sufficiently small ordinary sublevel cannot connect the former to the latter.
\end{proof}

\begin{cor}
For $n=15m$ there is a rational point with at least $2^m$ local complex analytic branches in each of the affine cones over the $n$th secants of the three-factor Segre of side $n$ and the cubic Veronese on $n$ variables.
\end{cor}
\begin{proof}
Take $m$ disjoint copies of $j_1(B)$. At the center the pair spaces are block diagonal in the $m$ old blocks and $m$ axial lines. The same argument gives a locally constant vector of $m$ axial counts on nearby concise length-$n$ tensors. Both symmetric families can be chosen independently in each block, giving all binary vectors arbitrarily close.

In either cone the respective diagonal orbit is Zariski open dense: independent factor bases form a dense open parameter set, their sums form one orbit over $\C$, and orbits are locally closed. Its points satisfy the uniqueness argument. Each irreducible local analytic branch meets this orbit in a connected dense subset after suitable shrinking. Indeed the complement is algebraic of smaller dimension than each branch, the regular locus of a sufficiently small irreducible representative is connected, and deleting a proper complex analytic subset of that manifold preserves connectedness \cite[Theorem 2.7 and Proposition 7.6]{i}. The remaining regular points are dense also in the orbit intersection. Thus a branch carries just one vector there. Every one of the finitely many vectors occurs along a sequence converging to the center, proving the bound.
\end{proof}
\paragraph{Positive optimal distance.}
Append a separate scalar $1/2$ in all modes to the rank-fourteen tensor $B$ of Theorem~\ref{failure}, keeping budget fourteen. The old flattening has fourteen singular values at least one from $B$, by disjoint supports. With an additional stabilizing scalar $M\ge1$ and budget fifteen the same strict gap persists. In each case the unique truncated flattening discards the $1/2$ term and is border feasible, so the distance is $1/2$. By compactness of bounded sublevels and uniqueness, sufficiently accurate fits approach that truncated array. The count argument still applies: the limiting pair spaces are the same, and for nearby ordinary fits one can first compress to mode images using nonvanishing minors. The same families with zero extra entries furnish both counts.

\section{Relation to prior work}
The scalar question is not the general rank-additivity conjecture. Buczy\'nski, Postinghel and Rupniewski \cite[Problem 2]{d} attribute this question to Landsberg, noting his 2014 Berkeley lectures. They ask whether adding a nonzero scalar in all three disjoint modes strictly increases complex border rank. Li, in his preprint submitted October 18, 2026 \cite[Section 2.3 before Theorem 2.7]{li}, explicitly records this unrestricted rank-one border-rank problem as open at that time. The rational example in Section~\ref{obstruction13} gives a negative answer over $\C$, and also over $\R$. We make no claim that thirteen is the smallest budget, and do not claim certified worldwide priority. Sch\"onhage \cite{b} gave nonadditivity for general order-three direct sums, with a larger-rank partner; \cite{c} treats higher order. Li's positive Hankel-summand results require restricted partners for border rank, not arbitrary tensors.

The small-summand theorem \cite[Theorem 1.2]{d} concerns ordinary rank, while its border-rank result \cite[Theorem 1.4]{d} concerns total mode dimensions at most four. The slice-space and zero-tangent tools occur in Ganz \cite[Proposition 6.1 and Lemma 6.2]{e}. The side-fourteen proof uses residual-point Galois permutations; the new deficient-middle obstruction instead uses a missing-point quadratic syzygy and an all-condition-number subspace argument. Numerical monodromy in tensor decomposition is studied in \cite{p}. The complex minimal-border-rank classifications \cite{m,n} and known generic product-span bounds \cite[Theorem 4.10]{bfz} provide algebraic context; our cancellation through six concerns arbitrary deficient formats and arbitrary numbers of scalar axes over both fields. Landsberg and Micha{\l}ek \cite[Section 5]{lm} developed border substitution; uniform deletion uses one fixed sequence for every final deletion. Ganz \cite[Theorem 13.1]{o} gives conditional additivity when his lower bound equals border rank for each summand, different from ours; \cite{ganzminimal} treats complexity of minimal border-rank recognition. The local branching result supplements work on limiting decompositions, orbit closures and rank-locus topology \cite{f,g,h}. The ill-posedness results \cite{j} concern existence of ordinary best fits; here the example changes the infimum itself. Metric stabilization concerns exact positive-loss approximation after scalar augmentation, distinct from generic critical-space descriptions \cite{dot} and semialgebraic regularity \cite{dil}.

\section*{Finite checks and supporting source}
The ancillary archive includes the full original proof supplement with \texttt{verify14.py}, \texttt{gen14table.py}, \texttt{checktable.py}, \texttt{Tensor14.tsv}, and the budget-thirteen mod-101 verifier, including common-limit pivots. The rational tensor at thirteen is specified by exact finite algebra operations in Section~\ref{obstruction13}; the verifier tests the finite-field rank and separation certificates, not the entire proof. Python 3 with NumPy and SymPy suffices for the verifiers; the side-fourteen table generator also uses python-flint. The paired obstruction rank checks are included in rational arithmetic. The proofs of the mathematical statements, including the transfer from modular to characteristic-zero ranks, are separate from numerical checks. The source archive is organized so the auxiliary PDFs, editable proofs and code can be consulted without network access.

\end{document}